%% file: cutoffs.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Conductor cutoffs, additive frequencies and GCD matrices},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ep}{\varepsilon}
\newcommand{\bb}{\mathcal B}
\newcommand{\ff}{\mathcal F}
\newcommand{\gggcd}{\mathcal G}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\PP}{\mathcal P}
\newcommand{\KK}{\mathcal K}
\newcommand{\UU}{\mathcal U}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Qcal}{\mathcal Q}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\makeatletter
\renewcommand*\l@section{\vskip3pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Conductor cutoffs, additive frequencies\\[3pt]
and GCD matrices\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
We compare two ways of removing low frequencies from a
bilinear sum in an arithmetic progression. One removes
characters of conductor at most $V$. The other removes
additive frequencies of reduced denominator at most $V$
after solving the congruence for the first variable.

Take lengths $V,V^2$ and normalize each difference by
$Q/V^{5/2}$ for moduli in $(Q,2Q]$. For any fixed nonzero
residue, the supremum of the mean square over two sequences
of signs is
\[
  \exp\left((2+o(1))\sqrt{\log V/\log\log V}\right)
                \qquad (V^{1+\delta}\le Q\le V^3).
\]
Every fixed smaller moment costs at most a power of the
logarithm. We determine the transition between these bounds.
The lower bound allows uniform cancellation at every additive
frequency in both sequences.

The sizes of the prime factors of the moduli supporting the
second moment obey the same variational formula as the prime
factors of indices supporting the norm of the matrix
$((d,e)/\sqrt{de})_{V/2<d,e\le V}$. Restricting to squarefree
integers with all primes congruent to $1$ modulo $4$ changes
the constant $2$ to $\sqrt2$, even with a prescribed M\"obius
sign.

On indices in a dyadic interval where no ratio other than
$1$ occurs more than $D_0$ times, the matrix norm is
$O(\sqrt{D_0})$. In particular it is $O_P(1)$ on the
values of a fixed integer polynomial $P(n)$ for $Y<n\le2Y$
and large $Y$ if $P$ has positive leading coefficient and
at least two distinct complex roots.
\end{abstract}
\tableofcontents
\clearpage
\input{comparison}
\input{profiles}
\input{projections}
\input{grids}
\input{upper}
\input{selection}
\input{signs}
\input{transition}
\input{polynomials}
\input{examples}
\input{references}
\end{document}

%% file: comparison.tex
\section{Two cutoffs in a bilinear sum}\label{sec:comparison}

In detecting $mn\equiv c\bmod q$ one may expand in
characters modulo $q$, or solve for $m$ and use additive
frequencies. At a prime modulus the conductor of each
nonprincipal character and the reduced denominator of each
nonzero frequency are both equal to the modulus. At a
composite modulus the additive expansion of a single
character can involve several reduced denominators.

We study the error made by passing between the two expansions
after cutting off their low frequencies. One of our questions
is how this error depends on the way we average over $q$.
It arises in passing from distribution estimates with
small conductors removed to sums of Kloosterman fractions,
as in \cite[Proposition 11.1]{Numerators}. We also ask which
prime factors of the moduli account for the difference between
the first and second moments of the error.

\subsect{Definitions}
Write $j\sim J$ for $J<j\le 2J$, and $e(x)=\exp(2\pi i x)$,
$e_q(x)=e(x/q)$. All logarithms are natural. Put
\[
  M,N\ge1,\qquad X=MN,\qquad 1\le Q\le X,\qquad \LL=\log(2X).
\]
On $m\sim M$, $n\sim N$, take complex coefficients with
\begin{equation}\label{eq:norms}
  \sum_m|\alpha_{q,m}|^2\le M,\qquad \sum_n|\beta_n|^2\le N.
\end{equation}
Only the second sequence must be common to the moduli.
For each $q\sim Q$ choose a reduced class $c_q$ and a
rectangle of subintervals of the two ranges. We may further
impose $m\le h_q(n)$ for any monotone real function, in
either direction. Denote the resulting region by $\Rcal_q$.
Write $f_\chi$ for the conductor of a character, taken to vanish
off the units. For $F,D\ge1$ put
\begin{align}
 C_q(F)&=\sum_{(m,n)\in\Rcal_q}\alpha_{q,m}\beta_n
 \left(\ind_{mn\equiv c_q\bmod q}
  -\frac1{\varphi(q)}
    \sum_{\substack{\chi\bmod q\\ f_\chi\le F}}
                          \overline{\chi(c_q)}\chi(mn)\right),
                                      \label{eq:cond}\\
 H_q(D)&=\frac1q\sum_{\substack{k\bmod q\\q/(k,q)>D}}
  \ \sum_{\substack{(m,n)\in\Rcal_q\\(n,q)=1}}
         \alpha_{q,m}\beta_n e_q\big(k(c_q/n-m)\big),\label{eq:den}\\
 T_q&=C_q(F)-H_q(D).                   \label{eq:T}
\end{align}
The division in \eqref{eq:den} takes place modulo $q$.
The sum includes nonunits $m$. We will see the effect
of this convention in Section~\ref{sec:signs}.

For $1\le p\le2$ write
\[
  \mathcal E_p=\left(\frac1Q\sum_{q\sim Q}
                  \abs{\frac QX T_q}^p\right)^{1/p}.
\]
A restriction on the moduli always leaves the factor $1/Q$
unchanged. We call the full collection of choices just
described the general class. The exponents in logarithmic
losses below are independent of the lengths and cutoffs.

\subsect{Estimates up to logarithmic factors}
Put
\[
  L=\min(F,D),\qquad U=\max(F,D),\qquad
  \mathcal T=\frac1L+\frac UN+\frac{U^2}X .
\]

\begin{thm}\label{th:comparison}
For every fixed $1\le p<2$ and all lengths,
\begin{equation}\label{eq:first}
         \mathcal E_p^2\ll_p \LL^{B_p}(\mathcal T+1/M).
\end{equation}
For each fixed $\eta>0$, if $M\ge N^{1/2+\eta}$ then
\begin{equation}\label{eq:second}
         \mathcal E_2^2\ll_\eta\LL^{B_\eta}\mathcal T.
\end{equation}
For $M,N,L$ sufficiently large and $U\le Q$,
\begin{equation}\label{eq:three}
         \sup\mathcal E_2^2\gg\mathcal T
\end{equation}
in the general class. The lower bound allows full rectangles.
\end{thm}

For instance, take $M=N=\sqrt X$, $F\le D=X^{1/2-\sigma}$
with $0<\sigma<1/2$ fixed. The resulting comparison costs
$\ll\LL^B(F^{-1/2}+X^{-\sigma/2})$ in $\mathcal E_2$,
uniformly for $Q\le X$. At $Q=X^{35/69}$ the remaining
frequencies satisfy $(k,q)<2X^{1/138+\sigma}$.
For prime $q>D$ they include every nonzero frequency.
To compare with \cite[Proposition~11.1]{Numerators},
restrict further to $F\le X^{1/64}$ and
$0<\sigma\le1/138$. The previous term involving $D$
was $\sqrt{(1+Q/M)D/N}$ up to logarithmic factors. At
$Q=X^{35/69}$ this is of order $X^{1/276-\sigma/2}$.
The new term $X^{-\sigma/2}$ saves a power throughout
this range. Estimating the sum of the remaining frequencies
is a separate problem.

\subsect{The boundary}
Take $V$ a positive integer tending to infinity, and let
\begin{equation}\label{eq:boundary}
 M=F=D=V,\qquad N=V^2,\qquad V^{1+\delta}\le Q\le V^3
\end{equation}
for fixed $0<\delta<2$. We use
\[
 y=\log V,\qquad S=\sqrt{y/\log y},\qquad
 H=\sqrt{y\log y},\qquad Z_q=\frac{\sqrt V\,Q}X |T_q|.
\]
For a set of moduli $\Qcal$ write
\[
       \av{A}=\frac1Q\sum_{\substack{q\sim Q\\q\in\Qcal}} A_q,\qquad
       \mathcal M_p=\av{Z^p}^{2/p}.
\]
Thus $\mathcal M_p=V\mathcal E_p^2$ on the chosen moduli.
In the next theorem we may take all moduli in the upper
bounds. For the lower bounds fix any integer $a\ne0$ and take
the moduli coprime to $a$.

By the sign class we mean full rectangles, $c_q=a\bmod q$,
and two sequences of signs $\alpha_m,\beta_n$ common to the
moduli and satisfying
\begin{equation}\label{eq:smallFT}
 \max\left(\sup_{\xi\in\R}\frac1M\abs{\sum_{m\sim M}\alpha_m e(m\xi)},
           \sup_{\xi\in\R}\frac1N\abs{\sum_{n\sim N}\beta_n e(n\xi)}
      \right)
        \le \exp(-y/\sqrt{\log y}).
\end{equation}
There is also a version in which $\alpha_m$ takes values
$\pm1$ on primes only and vanishes elsewhere. We state
lower bounds for both versions.

For a real parameter $t$ define
\begin{equation}\label{eq:phi}
 \lambda_t=\frac{\sqrt{t^2+4}-t}2,\qquad
 I_t=\int_1^\infty\frac{\dd u}{u(\lambda_t u+t)},\qquad
 \Phi(t)=\lambda_t+I_t .
\end{equation}
Here $\lambda_t(\lambda_t+t)=1$, so $I_0=1$ and
$I_t=-2(\log\lambda_t)/t$ for $t\ne0$.

\begin{thm}\label{th:transition}
Under \eqref{eq:boundary}, for each fixed $t\ge0$ put
$p_t=2/(1+t/H)$. In the general class and in either sign class,
\begin{equation}\label{eq:near-two}
       \log\sup\mathcal M_{p_t}=(\Phi(t)+o(1))S .
\end{equation}
For $1\le p<2$ fixed one has
$y^{-B_p}\ll\sup\mathcal M_p\ll y^{B_p}$.
All estimates are uniform in $Q$ in \eqref{eq:boundary}.
\end{thm}

In particular the best possible loss relative to
$\mathcal T=3/V$ in \eqref{eq:second} at the boundary is
$\exp((2+o(1))S)$. The example survives the use of a
fixed class and the cancellation in \eqref{eq:smallFT}.
It is obtained by correlating the two sequences through
functions of $mn$. Even in the version supported on primes
the signs on those primes are chosen in the construction.
This distinction matters for applications to prime
distribution.

\begin{cor}\label{cor:larger}
For every $0<\xi<2$, the estimate \eqref{eq:second} with
any fixed logarithmic loss can still fail if
$M=\lceil V\exp((2-\xi)S)\rceil$ and $N=V^2$.
Here $F=D=V$ and one may take $Q=\sqrt{MN}$, a fixed
class and either sign class.
\end{cor}

\subsect{Relation to earlier work}
Character orthogonality and the large sieve are standard
tools in progression problems. See Montgomery and
Vaughan~\cite{MV} for the large sieve and
Iwaniec and Kowalski~\cite[pp.~169--195]{IK} for the passage
to primitive characters. The comparison in
\cite[Section~11]{Numerators} removed a conductor cutoff
and inserted an additive cutoff in a range of nearly equal
lengths. We keep the relation $f\mid d$ between the
conductor and the denominator throughout the estimates.
In \eqref{eq:second} we also group the denominators according
to a divisor of $q/d$. This lets several of the additive
sums share a single use of Parseval.

The constant at the boundary leads to the matrix
$G(d,e)=(d,e)/\sqrt{de}$. Here the size of its indices
is important. For all indices up to $V$, Hilberdink
\cite[pp.~362--363]{Hilberdink} showed that the logarithm
of this norm has order $\sqrt{\log V/\log\log V}$.
Our choice of multiplicative weights follows the proof
of Soundararajan's resonator estimate
\cite[Theorem~2.1]{Sound}. For the problem in which
one prescribes the number of indices and can choose
their sizes, see Aistleitner, Berkes and Seip~\cite{ABS},
Bondarenko and Seip~\cite{BS}, and de la Bret\`eche and
Tenenbaum~\cite{BT}. For sufficiently rough sets of given
cardinality, Hauke-Treuer and Munsch \cite[Theorem~8]{HM}
bound a sum with weights $\min(c_m,c_n)$ for $c_m,c_n\ge0$.
Gounder and Schmidt \cite{GS} study both spectral norms
and unweighted averages with a lower bound on prime factors.
Here the indices lie in a prescribed dyadic interval.
We allow restrictions on the distribution of their prime
factors and treat the same restrictions for the moduli in
the cutoff problem.

In fact the constant $2$ for the matrix without arithmetic
restrictions follows already from \cite[Theorem~2.1]{Sound}.
On $1\le d\le V$ put $(Ax)_d=\sum_{k\le V/d}x_{dk}/\sqrt k$.
That theorem gives
$\sup_{\norm{x}_2=1}|\langle Ax,x\rangle|=\exp((1+o(1))S)$.
The operator norm is between this supremum and twice
its value, since $A$ is entrywise nonnegative and
$\norm{A}_{2\to2}\le\norm{A+A^*}_{2\to2}$. Now
\[
  \langle Gx,x\rangle
   =\sum_{d\le V}\frac{\varphi(d)}d\,|(Ax)_d|^2
\]
by the divisor sum for the totient, and
$\varphi(d)/d\gg 1/\log V$ by Mertens' theorem.
This gives $\log\norm G_{2\to2}=(2+o(1))S$.
Each block $(V/2^{j+1},V/2^j]$ can be scaled by $2^j$
into the last half without changing the kernel.
Cauchy--Schwarz in the displayed sum bounds the full norm
by the number of blocks times the norm on the last half.
Thus the same leading constant holds there. This argument
does not impose a distribution of prime factors or produce
the two sequences of signs for the progression problem.

The next section gives a common extremal formula for
the matrix and the two cutoffs. The upper bound for
the matrix illustrates the choice of weights in the
large sieve. The lower bound for the cutoffs requires
additional work to realize those weights by two sequences
of signs in a prescribed class. Section~\ref{sec:polynomial}
then shows how multiplicity bounds on ratios change the
answer. A count of common neighbors of two indices gives
a bounded norm on polynomial values, including those of
$n^2+1$ and $n(n+1)$. For the cutoffs this argument
leaves logarithmic losses from divisor weights.
Section~\ref{sec:examples} gives the three lower bounds
for general lengths, using different coefficients for
the three terms.

%% file: profiles.tex
\section{The distribution of the prime factors}\label{sec:profiles}

We first describe the moduli responsible for the loss in
Theorem~\ref{th:transition}. Take $t=0$ and all primes.
Suppose along a sequence of values of $V$ that
$\log\av{Z^2}=(2+o(1))S$. Give the moduli probabilities
proportional to $Z_q^2$. For every fixed $B>1$ we will show
that in probability
\begin{equation}\label{eq:distribution}
 \frac1{S^2}\sum_{y<p\le y^B} v_p(q)\longrightarrow
        \frac{1-B^{-2}}2,\qquad
 \frac1y\sum_{y<p\le y^B} v_p(q)\log p\longrightarrow 1-\frac1B.
\end{equation}
Here $v_p$ denotes the exponent of the prime $p$. In
particular, changing the range of moduli can alter the
answer even when they are still numerous. We give a form
that allows the primes to come from several prescribed sets.

Let $\PP_j$, $1\le j\le J$, be disjoint sets of primes with
\begin{equation}\label{eq:density}
      \#\{p\le x:p\in\PP_j\}\sim b_j x/\log x,\qquad
           b_j>0,\qquad b=\sum_j b_j .
\end{equation}
Call a positive integer admissible if all its prime divisors
lie in their union. On $[1,\infty)$ form the measures
\begin{equation}\label{eq:measures}
  \nu_{m,j}=\frac1{S^2}
       \sum_{\substack{p>y\\p\in\PP_j}}v_p(m)\delta_{u_p},
        \qquad u_p=\frac{\log p}{\log y},\qquad \nu_m=(\nu_{m,j})_j .
\end{equation}
Use the weak topology given by bounded continuous test
functions on the space of $J$-tuples of finite positive
measures. Write
\[
  |\nu|=\sum_j\int\dd\nu_j,\qquad
  m_1(\nu)=\sum_j\int u\dd\nu_j,\qquad
  \KK=\{\nu:m_1(\nu)\le1\}.
\]
For $m\le V$ we have $\nu_m\in\KK$, since the contribution
of a prime to $m_1$ is $v_p(m)\log p/y$.
For $m\le2V^3$ we have $m_1(\nu_m)\le4$ once $V$ is large.
Sets given by a fixed upper bound on the first moment are
compact by tightness and lower semicontinuity.

For $\nu\in\KK$, let $g_j(u)\dd u$ denote the absolutely
continuous part of $\nu_j$, and put
\begin{equation}\label{eq:entropy}
   \HH(\nu)=2\sum_j\int_1^\infty \sqrt{b_j g_j(u)/u}\dd u .
\end{equation}
Set $\HH(\nu)=-\infty$ off $\KK$. The contribution from
$u>B$ in \eqref{eq:entropy} is at most $2\sqrt{b/B}$ by
Cauchy--Schwarz. An atom uses part of the allowance on
$m_1$ without contributing to the integral.

For a set $\UU$ of such tuples, let $\gggcd_V(\UU)$ be the
spectral norm of
\begin{equation}\label{eq:gcd}
  G(d,e)=\frac{(d,e)}{\sqrt{de}},\qquad V/2<d,e\le V,
\end{equation}
restricted in both indices to admissible $d$ with
$\nu_d\in\UU$. We allow an additional requirement that
the indices be squarefree, with either a prescribed or an
unspecified M\"obius sign.

For \eqref{eq:boundary} and a fixed $t\ge0$, let
\[
  \bb_{V,t}(\UU)=\sup\av{Z^{p_t}\ind_{\nu_q\in\UU}}^{2/p_t}.
\]
Take admissible moduli coprime to $a$ and allow the same
options on squarefreeness and sign. The supremum may be
taken in the general class or in either sign class.
The two problems use the same size $V$ for the indices
of the matrix and the cutoffs. The moduli in the second
problem can be much larger.

\begin{thm}\label{th:variational}
Use either of the pairs
\[
  (\Acal_V,\mathcal J)=(\gggcd_V,\HH),\qquad
  (\Acal_V,\mathcal J)=(\bb_{V,t},\nu\mapsto \HH(\nu)-t|\nu|).
\]
For every open $\mathcal O$ and closed $\ff$,
\begin{align}
  \liminf_{V\to\infty}\frac{\log\Acal_V(\mathcal O)}{S}
       &\ge\sup_{\nu\in\mathcal O}\mathcal J(\nu), \label{eq:lower-set}\\
  \limsup_{V\to\infty}\frac{\log\Acal_V(\ff)}{S}
       &\le\sup_{\nu\in\ff}\mathcal J(\nu).       \label{eq:upper-set}
\end{align}
The bounds are uniform in the indicated range of $Q$.
The norm on an empty set is zero, and $\log0$ and the
supremum of the empty set mean $-\infty$.
\end{thm}

Here $\ff$ may be disjoint from $\KK$. The conclusion in
that case says that the restricted moment is smaller than
$\exp(-C S)$ for every fixed $C$. A modulus can have
$\log q$ much larger than $y$ while its measures converge
to a point of $\KK$. For example, a single additional
prime of size $V$ makes a contribution to $m_1$ of order
one but has mass $1/S^2$.

\subsect{Maximizers}
For $t\ge0$, let $z$ be the positive solution of
$z(z+t)=b$. Put
\begin{equation}\label{eq:maximizers}
  \dd\nu_{*,j}(u)=\frac{b_j\dd u}{u(zu+t)^2},\qquad
  \Phi_b(t)=z+b\int_1^\infty\frac{\dd u}{u(zu+t)}
           =\sqrt b\,\Phi(t/\sqrt b).
\end{equation}
The first moment of $\nu_*$ is $b/(z(z+t))=1$.
For any $\nu\in\KK$, with singular parts $\nu_j^s$,
completing a square gives
\begin{align}
  \Phi_b(t)-\big(\HH(\nu)-t|\nu|\big)
    ={}&z(1-m_1(\nu))+\sum_j\int(zu+t)\dd\nu_j^s(u) \notag\\
       &+\sum_j\int_1^\infty
        \left(\sqrt{(zu+t)g_j(u)}
              -\sqrt{\frac{b_j}{u(zu+t)}}\right)^2\dd u .
                                                        \label{eq:deficit}
\end{align}
Thus the maximum is $\Phi_b(t)$ and is attained only at
$\nu_*$. In particular, Theorem~\ref{th:variational}
gives \eqref{eq:near-two} upon taking all primes in one set.

The function $\HH$ is upper semicontinuous by
Lemma~\ref{lem:dual} below. Compactness now gives a strict
gap in the exponent outside any fixed neighborhood of
$\nu_*$. If a sequence of data satisfies
\[
   \log\mathcal M_{p_t}=(\Phi_b(t)+o(1))S,
\]
the measures $\nu_q$ converge in probability to $\nu_*$
when the moduli are sampled with probabilities proportional
to $Z_q^{p_t}$. In the case $t=0$ the limiting densities
are $(b_j/b)u^{-3}$. Integrating against the indicators of
$[1,B]$ and against $u\ind_{[1,B]}$ gives
\eqref{eq:distribution}, since neither endpoint is an atom.

For the matrix, the logarithm of the norm is
$(2\sqrt b+o(1))S$. The same convergence holds for the
indices of a unit eigenvector $x$ for the largest
eigenvalue $\rho$, sampled with probabilities $|x_d|^2$.
Indeed $G$ is positive semidefinite by
$(d,e)=\sum_{j\mid d,\,j\mid e}\varphi(j)$.
If $x_E$ denotes the restriction to indices whose measures
belong to a closed set $E$ excluding the maximizer at $t=0$,
then
\[
  \rho\norm{x_E}_2^2
    =\langle Gx,x_E\rangle
       \le\sqrt{\rho\,\gggcd_V(E)}\norm{x_E}_2 .
\]
Consequently $\norm{x_E}_2^2\le\exp(-c_E S)$ for some $c_E>0$
and all sufficiently large $V$.

For example, consider the two classes $1,3\bmod 4$ of odd
primes, adjoining $2$ to the first set if desired.
In \eqref{eq:distribution} each class accounts for half of
each limit. If only primes congruent to $1$ modulo $4$ are
allowed, the constant in the logarithm of the full
second moment and of the matrix norm becomes $\sqrt2$.
It is unchanged by prescribing a M\"obius sign.
Section~\ref{sec:polynomial} gives a different result
for the matrix on the values of $n^2+1$.

\subsect{A dual expression}
For a tuple $w=(w_j)$ of real continuous functions of
compact support on $[1,\infty)$ write
$\nu(w)=\sum_j\int w_j\dd\nu_j$.
For $z>0$ require $r_j(u)=zu+w_j(u)>0$ everywhere, and put
\[
        I(z,w)=\sum_j b_j\int_1^\infty\frac{\dd u}{u r_j(u)} .
\]

\begin{lem}\label{lem:dual}
For every tuple of finite positive measures,
\[
   \HH(\nu)=\inf_{z,w}\big(z+I(z,w)+\nu(w)\big).
\]
In particular $\HH$ is upper semicontinuous.
\end{lem}

\begin{proof}
If $m_1(\nu)>1$, choose a continuous $\chi$ of compact
support with $0\le\chi\le1$ and
$\sum_j\int \chi(u)u\dd\nu_j>1$.
Take $w_j(u)=\chi(u)(1-zu)$ and let $z$ tend to infinity.
The integrals in $I(z,w)$ stay bounded, and $z+\nu(w)$
tends to $-\infty$.

Otherwise fix $z$ and write $\dd\rho_j=b_j\dd u/u$.
The quantity to be minimized becomes
\[
  z(1-m_1(\nu))+\sum_j
    \left(\int r_j\dd\nu_j+\int\frac{\dd\rho_j}{r_j}\right).
\]
On a compact interval with finite measures $\nu,\rho$,
the infimum of the corresponding parenthesis over continuous
positive $r$ is
\[
     2\int\sqrt{\frac{\dd\nu}{\dd\ell}\frac{\dd\rho}{\dd\ell}}
                   \dd\ell,\qquad \ell=\nu+\rho.
\]
The lower bound follows from the arithmetic-geometric mean
inequality. For the upper bound first minimize pointwise on
$[1/K,K]$. Approximate the measurable minimizer in $L^1(\ell)$
by continuous functions in this range. Let $K$ tend to
infinity, using the cost of the constant function $1$
for domination.

Use this argument on $[1,B]$ and extend the test function
to agree with $zu$ outside a compact interval. A continuous
interpolation on a sufficiently short interval to the right
of $B$ has arbitrarily small cost for each fixed test on
$[1,B]$. The two tail integrals with $r_j=zu$ tend to zero
as $B$ increases. We obtain the infimum
$z(1-m_1(\nu))+\HH(\nu)$ at fixed $z$. Now send $z$ to zero.
\end{proof}

%% file: projections.tex
\section{Conductor and denominator blocks}\label{sec:projections}

Write $\tau$ for the divisor function and use $\ll_*$ to
allow a factor $\LL^B$ with $B$ depending only on the fixed
parameters. All sums over primitive characters carry a star.
A star on a sum of residues means that only units are used.

\subsect{Regions}
It suffices in all upper bounds to consider unions of
rectangles $J_i\times I_i$ disjoint in each coordinate,
allowing an extra factor $O(\LL)$ in the norm.
Indeed, for each $n$ decompose the allowed prefix of the
$m$ interval into maximal nodes of a binary interval tree,
padding the interval to a power of two. At any depth there
is at most one such node for this $n$. As $n$ varies,
a given node is used for an interval of $n$, since the
prefix length is monotone and must lie between two fixed
bounds. Sum the norms over depths. In the proof of
Theorem~\ref{th:variational} we use this argument only
for sufficiently large $V$ that $p_t\ge1$.

\subsect{The two expansions}
At a fixed modulus put
\[
  A_i(\xi)=\sum_{m\in J_i}\alpha_{q,m}e(-m\xi),\qquad
  B_i(\chi)=\sum_{n\in I_i}\beta_n\chi(n).
\]
On the units modulo $q$ form the vector
\[
 v_i(x)=\sum_{\substack{n\in I_i,\ (n,q)=1\\c_q/n\equiv x\bmod q}}\beta_n
\]
and extend by zero. Its expansion in characters has
coefficients $\overline{\chi(c_q)}B_i(\chi)/\varphi(q)$.
The expression $C_q(F)$ retains the conductors $f>F$.
The expression $H_q(D)$ takes the additive expansion of
the extended vector and retains the reduced denominators
$d>D$.

If $k/q=b/d$ in lowest terms, the additive coefficient of
a character of conductor $f$ is given by
\begin{equation}\label{eq:chi-d}
 \frac1{\varphi(q)}\sum_{x\bmod q}\chi(x)e_q(kx)
  =
  \begin{cases}
    \overline{\chi_d(b)}\,\tau_{\chi_d}/\varphi(d),& f\mid d,\\
    0,& f\nmid d .
  \end{cases}
\end{equation}
Here $\chi_d$ is induced modulo $d$ and
$\tau_{\chi_d}=\sum_{x\bmod d}\chi_d(x)e_d(x)$.
This follows by averaging over the fibers of reduction on
units. For $f\mid d$,
\begin{equation}\label{eq:gauss-induced}
   |\tau_{\chi_d}|^2=f\mu^2(d/f)\ind_{(d/f,f)=1}.
\end{equation}
Indeed, impose coprimality to $d/f$ by M\"obius inversion
in the sum with the primitive character of conductor $f$.
After factoring out a divisor $h\mid d/f$ the sum of the
additive phases over a fiber modulo $f$ vanishes unless
$h=d/f$. The primitive Gauss sum has absolute value $\sqrt f$.
These identities include the trivial modulus.

We record the effect on the units for later use.
Let $K_q(m,n)$ be the kernel of $T_q$, before inserting
the coefficients and the region.

\begin{lem}\label{lem:law}
For $(mn,q)=1$,
\begin{equation}\label{eq:law}
 K_q(m,n)=\frac1{\varphi(q)}
 \sum_{\chi\bmod q} b_{q,f_\chi}\overline{\chi(c_q)}\chi(mn),
 \qquad b_{q,f}=\ind_{f>F}-\Pp_{q,f}(d>D).
\end{equation}
The law $\Pp_{q,f}$ starts at $f$ and multiplies by
each prime $p\mid q$, $p\nmid f$, independently with
probability $1/p$.
\end{lem}

\begin{proof}
Write $c_d(x)=\sum_{b\bmod d}^*e_d(bx)$ for the Ramanujan sum.
On units the additive kernel at reduced denominator $d$
is $c_d(c_q/(mn)-1)/q$. In its character expansion with
normalization $1/\varphi(q)$ the weight at conductor $f$
vanishes unless $f\mid d$. Summing over the units modulo $d$
gives a product of two conjugate Gauss sums. The weight is
\begin{equation}\label{eq:mass}
       \frac{\varphi(q)}q\frac{|\tau_{\chi_d}|^2}{\varphi(d)}
       =\frac{\varphi(q)}q\frac f{\varphi(d)}
                       \mu^2(d/f)\ind_{(d/f,f)=1}.
\end{equation}
Indeed, the sum before normalization at $c_q=1$ is
$\sum_b^* e_d(-b)\sum_x^*\chi_d(x)e_d(bx)$ after inversion
on the units. In \eqref{eq:mass} the factor at $p\mid f$
is $1$. For $p\mid q$, $p\nmid f$, the local factor
is $1-1/p$ if $p\nmid d$ and $1/p$ if $p\parallel d$.
Higher exponents in $d$ give zero for these primes.
\end{proof}

\subsect{Dyadic blocks}
Take dyads $f\sim R,\ d\sim Y$, starting at $1/2$.
The block of $T_q$ is
\[
  \frac1q\sum_{\substack{d\mid q\\d\sim Y}}\sum_{b\bmod d}^*
                    \sum_i A_i(b/d)V_i(b,d),
\]
where $V_i$ is the sum over characters of conductor $f\sim R$
of the right side of \eqref{eq:chi-d} multiplied by
\[
    \overline{\chi(c_q)} B_i(\chi)
                    \left(\ind_{f>F}-\ind_{d>D}\right).
\]
Since $f\mid d$ is necessary, any nonzero block has
\begin{equation}\label{eq:dyads}
               Y>L/2,\qquad R\le U,\qquad R\le 2Y .
\end{equation}

Write $B_q(f)^2=\sum_{f_\chi=f}\sum_i|B_i(\chi)|^2$ for
characters modulo $q$. For any positive weight $W$, put
\[
 \Acal_q(Y,W)=\sum_{\substack{d\mid q\\d\sim Y}}
                  \frac1{W(q/d)}\sum_b^*\sum_i|A_i(b/d)|^2 .
\]
Distinct characters modulo $q$ factoring through $d$
induce distinct characters on its units. Orthogonality in
$b$ and \eqref{eq:gauss-induced} give
\begin{equation}\label{eq:block}
 \abs{T_q(R,Y)}^2
   \ll_* \frac{\Acal_q(Y,W)}{Q^2}\frac RY
      \sum_{\substack{f\mid q\\f\sim R}} B_q(f)^2
                  \sum_{h\mid q/f}W(h).
\end{equation}
In fact the factor before summing over $d$ is at most
$f/\varphi(d)$ on the character side of Cauchy--Schwarz,
and $h=q/d$ divides $q/f$. For $W=1$, Parseval separately
at each $d$ gives
\begin{equation}\label{eq:parseval}
           \Acal_q(Y,1)\ll \tau(q) M(M+Y).
\end{equation}
For an individual modulus $l$ the elementary estimate used here is
\begin{equation}\label{eq:grid}
        \sum_{b\bmod l}\sum_i |A_i(b/l)|^2\ll M(M+l).
\end{equation}
Indeed, after Parseval on residues modulo $l$, apply
Cauchy--Schwarz to each residue class and use the disjointness
of the $J_i$.

\subsect{A weighted large sieve for induced characters}
We give a form in which the cost of the weight can be
tracked to first order in the logarithm. A set of allowed
integers will mean either all positive integers or the
integers composed of a specified set of primes. In estimates
with such a restriction $q$ must be allowed, and hence so
are its divisors. We write $\sum^{\rm a}$ for this restriction.

\begin{lem}\label{lem:induction}
Let $W_0$ be a positive submultiplicative function on
the allowed integers and $Z$ a positive completely
multiplicative function. Write
\[
  E(s)= W_0(s)\prod_{p\mid s}(1+1/Z(p)),\quad
  D_1=\sideset{}{^{\rm a}}\sum_{s\le2X}\frac{E(s)}s,\quad
  D_2=\max_{n\le2N}
       \sideset{}{^{\rm a}}\sum_{g\mid n}\frac{\mu^2(g)Z(g) E(g)}g .
\]
For $1/2\le R\le2Q$,
\begin{equation}\label{eq:induction}
 \frac1Q\sideset{}{^{\rm a}}\sum_{q\sim Q}
       \sum_{\substack{f\mid q\\f\sim R}}W_0(q/f) w(f) B_q(f)^2
    \ll_* D_1D_2\, N^2(1/R+R/N).
\end{equation}
One may take $w=1$ throughout. One may also take $w=\tau$
if $N\le R^{2-1/k}$ for a fixed integer $k\ge2$,
allowing the logarithmic exponent to depend on $k$.
\end{lem}

\begin{proof}
We first need
\begin{equation}\label{eq:primitive}
 \sum_{f\sim R}w(f)\sideset{}{^*}\sum_{\psi\bmod f}
       \abs{\sum_{n\sim N} b_n\psi(n)}^2
       \ll_*(N+R^2)\norm b_2^2 .
\end{equation}
For $w=1$ this is the usual large sieve for primitive
characters. To see the version with $w=\tau$, use
\begin{equation}\label{eq:little-divisor}
    \tau(f)\le 2^k\sum_{\substack{d\mid f\\d\le f^{1/k}}}
                                    \tau(d)^{2k-1}.
\end{equation}
Remove all prime factors exceeding $f^{1/k}$ with
multiplicity. Pack the remaining primes in order, starting
a new group just when adding a prime would make the
product exceed $f^{1/k}$. Any two consecutive groups have
combined product greater than $f^{1/k}$, so at most $2k-1$
groups occur. Use the group with the largest divisor
count, or the empty product if there is none.

For $d\mid f$ the reduced frequencies with denominators
$f\sim R$ are separated by at least $d/(4R^2)$.
The primitive Gauss sum identity and orthogonality bound
the contribution of the primitive characters by the
additive sum of squares at these frequencies. The large
sieve~\cite{MV} and \eqref{eq:little-divisor} thus give a cost
of at most
\[
  \ll\sum_{d\le(2R)^{1/k}}\tau(d)^{2k-1}(N+R^2/d)
                    \ll_* NR^{1/k}+R^2\ll R^2.
\]
We use the elementary fixed moments of the divisor
function here and below. For integral $j\ge1$ they follow
from $\tau(n)^j\le\tau_{2^j}(n)$ and harmonic summation
over the factors of an ordered product.

Write $q=fs$. On an interval fixed in advance, with
coefficients $b_n$, the character induced from $\psi$
gives a sum whose square is at most
\[
  \prod_{p\mid s}(1+1/Z(p))
       \sum_{g\mid s}\mu^2(g)Z(g)
          \abs{\sum_{g\mid n}b_n\psi(n)}^2
\]
by inclusion-exclusion and Cauchy--Schwarz. The averaging
in $s$ uses
\[
 \frac1Q\sideset{}{^{\rm a}}\sum_{\substack{s\sim Q/f\\g\mid s}}E(s)
     \le\frac{2E(g)}{fg}\sideset{}{^{\rm a}}\sum_{h\le 2X}\frac{E(h)}h .
\]
This follows by writing $s=gh$ and using submultiplicativity.
Apply \eqref{eq:primitive} with $b_n\ind_{g\mid n}$, dropping
the restriction to allowed conductors in a nonnegative sum.
On interchanging $g$ and $n$ in the squared norm the cost
is bounded by $D_2$. Together with $D_1$ and the factor
$O(1/R)$ this gives \eqref{eq:induction} on a fixed interval.

For the variable $I_i$ embed the $n$ interval in a fixed
binary tree as above. Write each $I_i$ as a union of
$O(\LL)$ maximal nodes and apply Cauchy--Schwarz.
At each depth, no node is used twice for the same $q$.
Extend the sum for each node to all allowed $q$ and
apply the fixed interval estimate. The squared coefficient
norms sum to at most $N$ at each depth.
\end{proof}

In particular one can insert any fixed power of $\tau(q/f)$
in \eqref{eq:induction} at logarithmic cost, by taking $Z=1$.
Indeed $E(s)$ is then bounded by a fixed power of $\tau(s)$
and the harmonic sums defining $D_1,D_2$ cost at most powers
of $\LL$.

%% file: grids.tex
\section{A cover by common grids}\label{sec:grids}

Here we prove \eqref{eq:first} and \eqref{eq:second}.
For moments below two we can average the whole divisor
count in \eqref{eq:parseval}. For the second moment we
need to pay for denominators with a weight depending on
the quotient $q/d$.

\begin{lem}\label{lem:grids}
For $0<\ep<1$, put $a=\lceil4/\ep\rceil$.
Then for each $q$,
\begin{equation}\label{eq:cover}
     \Acal_q(Y,\tau^a)\ll\log(2q) M(M+Yq^\ep)
\end{equation}
with an absolute constant.
\end{lem}

\begin{proof}
Suppose $q>1$. For each $p^v\parallel q$ list the numbers
$p^{2^j}$ with $2^j\le v$. The sum of the logarithms of
all entries is less than $2\log q$. A divisor $s=q/d$ selects
a subset of this list by the binary expansions of its prime
exponents. If $s$ selects $k$ entries then $\tau(s)\ge2^k$,
since the subproducts are distinct divisors of $s$.

Partition the full list by
\[
          2^i\log 2\le\log u<2^{i+1}\log 2.
\]
Let $l_i$ be the size of group $i$ and $k_i$ the number
selected there. Keep all selected entries from groups with
$k_i>l_i/a$. Denote their product by $h$. In each remaining
group the sum of the logarithms of selected entries is
at most $2/a$ times the sum over that group. Hence
\[
          \log(s/h)\le (4/a)\log q,\qquad
          d\mid q/h,\qquad q/h\le 2Yq^\ep
\]
when $d\sim Y$. For a fixed $h$ the reduced frequencies are
distinct points of the single grid modulo $q/h$.
Apply \eqref{eq:grid} once to this grid.

The sum over $h$ of the upper bounds for the weights
$\tau(s)^{-a}$ costs at most
\[
       \prod_{i:l_i>0}\left(1+\sum_{k>l_i/a}
                     \binom{l_i}{k}2^{-ak}\right)
                 \le 2^{\#\{i:l_i>0\}}\ll\log(2q).
\]
Here the 1 accounts for an empty contribution to $h$,
regardless of which of the discarded entries were selected.
The case $q=1$ follows from \eqref{eq:grid}.
\end{proof}

\begin{proof}[Proof of the upper bounds in Theorem~\ref{th:comparison}]
First take $W=1$ in \eqref{eq:block}. By \eqref{eq:parseval}
and Lemma~\ref{lem:induction} with $W_0=\tau$, $w=1$,
a block satisfies
\[
  \frac Q{X^2}\sum_{q\sim Q}\frac{|T_q(R,Y)|^2}{\tau(q)}
   \ll_* \left(\frac1Y+\frac1M\right)(1+R^2/N)
   \ll \mathcal T+\frac1M
\]
by \eqref{eq:dyads}. For $p<2$, H\"older's inequality
requires only the moment of order $p/(2-p)$ of $\tau(q)$
on the dyad. This proves \eqref{eq:first} after summing
over the $O(\LL^2)$ blocks and the depths of the region
decomposition.

Now take $M\ge N^{1/2+\eta}$. Fix $\ep>0$ small enough
in terms of $\eta$ that $M\ge \sqrt N X^{2\ep}$.
If $R\le MX^{-\ep}$, apply Lemma~\ref{lem:grids}
in \eqref{eq:block}. The divisor sum there is at most
$\tau(q/f)^{a+1}$. Lemma~\ref{lem:induction} with $w=1$
gives
\[
 \frac Q{X^2}\sum_{q\sim Q}|T_q(R,Y)|^2
   \ll_*\left(\frac1Y+\frac{X^\ep}M\right)(1+R^2/N)
   \ll\mathcal T .
\]
Indeed $R^2/Y\le 2U$, $X^\ep R/M\le1$ and
$X^\ep/M\le N^{-1/2}\le(1/L+U/N)/2$.

For $R>MX^{-\ep}$ we have $R>\sqrt N X^\ep$.
In particular $N\le R^{2-1/k}$ for a sufficiently large
fixed integer $k$ since $R\le2X$ and we may assume $X$
large. Use $W=1$ again. In \eqref{eq:block}, after using
\eqref{eq:parseval}, bound $\tau(q)$ by $\tau(f)\tau(q/f)$
in each term. Lemma~\ref{lem:induction} with $w=\tau$
applies and yields the bound
$\ll_*(1/Y+1/M)(1+R^2/N)\ll_*\mathcal T$.
Sum the norms as before.
\end{proof}

%% file: upper.tex
\section{Upper bounds with prescribed prime factors}\label{sec:upper}

We prove \eqref{eq:upper-set}. In this section $z,w,r_j$
are fixed as in Lemma~\ref{lem:dual}. All allowed integers
are admissible in the sense of Section~\ref{sec:profiles}.
Use the completely multiplicative weight given on the
allowed primes by
\begin{equation}\label{eq:W-primes}
 W(p)=
 \begin{cases}
   \sqrt p,&p\le y,\\
   \max(1,S/r_j(u_p)),&p>y,\ p\in\PP_j .
 \end{cases}
\end{equation}
For $V$ sufficiently large, $1\le W(p)\le\sqrt p$.
Write $J_0(s)=\sum_{d\mid s}1/W(d)$.
This function is submultiplicative by its local factors.

\begin{lem}\label{lem:Euler}
Take $X\le V^A$ with $A$ fixed, $N\le X$.
On admissible integers,
\begin{equation}\label{eq:firstEuler}
          \max_{f\le V} J_0(f)e^{-S\nu_f(w)}
                        \le e^{(z+o(1))S}.
\end{equation}
In Lemma~\ref{lem:induction} take
\begin{equation}\label{eq:choice}
    W_0(s)=W(s)J_0(s)^2 e^{-S\nu_s(w)},\qquad
                   Z(p)=(\log(3p))^{1/4}.
\end{equation}
Then $D_1\le \exp((I(z,w)+o(1))S)$ and
$D_2\le\exp(o(S))$.
\end{lem}

\begin{proof}
The primes $p\le y$ contribute $O(\sum_{p\le y}p^{-1/2})
=O(\sqrt y/\log y)=o(S)$ to the logarithm in
\eqref{eq:firstEuler}. At $p>y$ use
\[
  \log J_0(p^v)\le v/W(p)
               \le v(zu_p+w_j(u_p))/S.
\]
The term in $w_j$ cancels and the contribution from $zu_p$
is at most $zS$ by $m_1(\nu_f)\le1$.

For $D_1$, take the Euler product up to $2X$. The terms
of degree at least two in the local sums cost $O(\log y)$
in the logarithm. Indeed
\[
  \frac{E(p^v)}{p^v}
       \le 2(v+1)^2\left(e^{O_w(1/S)}/\sqrt p\right)^v
\]
with the exponential absent when $p\le y$.
The primes $p\le y$ have total first-degree cost $o(S)$.
For the others, $W(p)J_0(p)^2=W(p)+2+1/W(p)$, and
$Z(p)$ tends uniformly to infinity. Thus
\begin{equation}\label{eq:int-primes}
     \log D_1\le o(S)+(1+o(1))S
         \sum_j\sum_{\substack{p>y\\p\in\PP_j}}
                       \frac1{p r_j(u_p)}
                   =(I(z,w)+o(1))S.
\end{equation}
For the last equality use \eqref{eq:density} and partial
summation. On each fixed compact interval in $u$, the
measures $\sum_{p\in\PP_j,\,p>y}p^{-1}\delta_{u_p}$
converge against continuous functions and interval indicators
to $b_j\dd u/u$. The tail $u>B$ for $B$ sufficiently large
contributes $O(1/(zB))$ to the sum before multiplication
by $S$, since there $r_j(u)=zu$.

Lastly
\[
  \log D_2\ll_w \max_{n\le2N}
       \sum_{p\mid n}\frac{(\log(3p))^{1/4}}{\sqrt p}
       \ll_A \frac{\sqrt y}{(\log y)^{3/4}}=o(S).
\]
For $p\le y$ sum over all primes. There are $O_A(y/\log y)$
larger prime factors of $n$.
\end{proof}

\subsect{The matrix}
Let $x_d$ be supported on a collection of the allowed
indices for \eqref{eq:gcd}. Then
\begin{align}
  \sum_{d,e}G(d,e)x_d\bar x_e
   &=\sum_j\frac{\varphi(j)}j
                   \abs{\sum_m x_{jm}/\sqrt m}^2\notag\\
   &\le \left(\sideset{}{^{\rm a}}\sum_{m\le V}\frac{W(m)}m\right)
                    \sum_{d\le V}|x_d|^2 J_0(d). \label{eq:matrix-upper}
\end{align}
The first factor has the same upper bound as $D_1$, by
the proof of \eqref{eq:int-primes} with $w$ kept in
\eqref{eq:W-primes} and the other factors in $E$ omitted.
Thus on indices with $\nu_d(w)<\nu(w)+\ep$, the norm
is at most
\begin{equation}\label{eq:localbound}
        \exp\big((z+I(z,w)+\nu(w)+\ep+o(1))S\big).
\end{equation}

\subsect{The projections}
We claim that under \eqref{eq:boundary},
\begin{equation}\label{eq:mgf}
        \av{Z_q^2 e^{-S\nu_q(w)}}
                      \le e^{(z+I(z,w)+o(1))S}.
\end{equation}
In \eqref{eq:block}, by \eqref{eq:grid} separately for
each denominator we have
$\Acal_q(Y,W)\ll M(M+Y)J_0(q)$. Put $s=q/f$.
Summing the weights on the character side gives exactly
$\sum_{h\mid s}W(h)=W(s)J_0(s)$. By submultiplicativity
and the identity $\nu_q=\nu_f+\nu_s$,
\[
   e^{-S\nu_q(w)}J_0(q)W(s)J_0(s)
        \le \big(e^{-S\nu_f(w)}J_0(f)\big) W_0(s).
\]
Here $f\le V$ on the contributing terms. Apply
\eqref{eq:firstEuler} and then Lemma~\ref{lem:induction}
with \eqref{eq:choice} and no weight on the conductor.
The remaining factor from the block estimate is
\[
             M(1/Y+1/M)(1+R^2/N)\ll1
\]
since $Y>V/2$, $R\le V$ and $N=V^2$.
The losses in summing over regions and blocks are
$e^{o(S)}$, proving \eqref{eq:mgf}.

For later use the same argument with all primes in one
set, $z=1$ and $w=0$, proves the following estimate
for general lengths. If $U\le V$ and $X\le V^A$ for a
fixed $A$, then
\begin{equation}\label{eq:uniform}
       \mathcal E_2^2\le
           \exp((2+o(1))S)(\mathcal T+1/M).
\end{equation}
Indeed, use \eqref{eq:dyads} in place of
$Y>V/2$, $R\le V$, and omit the extra normalizing factor $M$
on the left. The restriction $f\le U$ follows from the
multiplier and $f\mid d$.

To pass to $p_t$ we need the size of the set of moduli.
For $k(q)=\sum_{p>y}v_p(q)$ and $h>0$ fixed,
\begin{equation}\label{eq:scarcity}
  Q^{-1}\#\{q\sim Q:k(q)\ge hS^2\}\le\exp((-h+o(1))y).
\end{equation}
In fact take $v=y/(\log y)^3$. Majorize $v^{k(q)}$ by
the sum of $v^{\Omega(d)}$ over divisors $d\mid q$ whose
prime factors all exceed $y$. Its mean is at most
\[
  2\prod_{y<p\le 2X}(1-v/p)^{-1}
                  \le\exp(O(v\log y))=\exp(o(y)).
\]
Markov's inequality gives \eqref{eq:scarcity}.

Restrict to a neighborhood of $\nu$ where
$\nu_q(w)<\nu(w)+\ep$ and $|\nu_q|>|\nu|-\ep$.
On admissible integers $k(q)=S^2|\nu_q|$.
By H\"older's inequality, the normalized $p_t$ norm
squared over this neighborhood is bounded by the normalized
second moment there times the proportion of moduli to the
power $2/p_t-1=t/H$. From \eqref{eq:mgf} and
\eqref{eq:scarcity}, its logarithm divided by $S$ is at most
\[
       z+I(z,w)+\nu(w)-t|\nu|+(1+t)\ep+o(1).
\]
For $|\nu|\le\ep$ the trivial count suffices.

\begin{proof}[Conclusion of the proof of \eqref{eq:upper-set}]
At each point choose $z,w$ from Lemma~\ref{lem:dual}
within $\ep$ of the infimum, or below an arbitrary negative
bound when the infimum is $-\infty$. Use the corresponding
neighborhood above or in \eqref{eq:localbound}.
A finite subcover suffices for the intersection of the
closed set with $\{m_1\le4\}$. For the projections sum the
moments. For the matrix, partition the indices among the
neighborhoods. If the diagonal restrictions have norms
$\rho_i$ and $x_i$ are the restricted vectors, positivity
gives
\[
    \langle Gx,x\rangle
       \le \left(\sum_i\sqrt{\rho_i}\norm{x_i}_2\right)^2
       \le \left(\sum_i\rho_i\right)\norm x_2^2 .
\]
Let $\ep$ decrease to zero.
\end{proof}

%% file: selection.tex
\section{Selecting indices for the lower bounds}\label{sec:selection}

Fix an open set $\mathcal O$ as in
Theorem~\ref{th:variational}. It suffices to realize the
lower bound at tuples in $\mathcal O\cap\KK$ of the form
\begin{equation}\label{eq:simple}
 \dd\nu_j=g_j(u)\dd u,\qquad
  g_j\ge0\ \text{step functions supported on }[1,B],
                    \qquad m_1(\nu)<1 ,
\end{equation}
where $B>1$ is fixed. Indeed, truncate each measure at a
large finite endpoint, and spread the mass in each cell
of a fine interval partition uniformly over that cell.
On a fixed compact interval, the averages of the absolutely
continuous densities converge in $L^1$, and their square
roots converge in $L^2$. The contribution from spreading
the singular mass can only increase the integrals of the
square roots. The change in the first moment on the compact
interval tends to zero with the mesh. Scale the measures
down by a factor tending to one if necessary to ensure
the strict inequality in \eqref{eq:simple}. This gives weak
approximation, with convergence of total masses and of
$\HH$ by the tail bound and Lemma~\ref{lem:dual}.

\subsect{A multiplicative weight}
For $y<p\le y^B$ and $p\in\PP_j$ put
\[
  R_p=\frac{S}{\sqrt p}\sqrt{\frac{u_p g_j(u_p)}{b_j}},\qquad
  a_d=\frac{\prod_{p\mid d}R_p}{\prod_p\sqrt{1+R_p^2}}
\]
on the squarefree subproducts of these primes.
All other weights are zero. Thus $\sum_d a_d^2=1$.
For squarefree $d,e$ let
$\Delta(d,e)=\omega(de/(d,e)^2)$ be the number of primes
dividing exactly one of them.
For $z=1,2$ we have
\begin{align}
  \sum_{d,e}a_da_e G(d,e)z^{\Delta(d,e)}
     &=\prod_p\left(1+\frac{2zR_p}{\sqrt p(1+R_p^2)}\right)
                                                    \notag\\
     &=\exp\big((z\HH(\nu)+o(1))S\big).              \label{eq:resonator}
\end{align}
Indeed $\max_p R_p=o(1)$ and the limiting integrals
follow from \eqref{eq:density} as in \eqref{eq:int-primes}.
In particular the sum with $z=1$ has precisely the exponent
in \eqref{eq:entropy}.

Choose fixed numbers
\[
   m_1(\nu)<\theta<1,\qquad
   0<\sigma<\min(1-\theta,\delta).
\]
Choose a basic neighborhood $\UU$ of $\nu$ inside
$\mathcal O$, specified by finitely many test functions
and small tolerances. Include the constant function $1$
and require $\big||\nu_d|-|\nu|\big|<\eta$ there, where
$\eta>0$ can be arbitrarily small. We can make $\UU$ and
$\eta$ small enough that adding a positive measure of
mass at most $2\eta$ to any point of $\UU$ keeps it
inside $\mathcal O$.

\begin{lem}\label{lem:select}
There are $1\le D_0\le V^\theta$ and nonnegative
$\gamma_d$ supported on
\[
   D_0\le d<4D_0/3,\quad d\le V^\theta,\quad
          \nu_d\in\UU,\quad a_d>0
\]
with $\sum_d\gamma_d^2\le1$ and
\begin{align}
  \max_d\gamma_d^2
       &\le D_0^{-1} \exp\big((|\nu|+\eta+o(1))y\big),\label{eq:maxweight}\\
  \sum_{d,e}\gamma_d\gamma_e G(d,e)2^{\Delta(d,e)}
       &\le e^{O(S)},                                      \label{eq:absolute}\\
  \sum_{\substack{d,e\\ e/(d,e)>V^\sigma}}
         \gamma_d\gamma_e G(d,e)2^{\Delta(d,e)}
       &\ll V^{-c}                                         \label{eq:remote}
\end{align}
for some fixed $c>0$. Moreover,
\begin{equation}\label{eq:massgood}
   \sum_{\substack{d,e\\ e/(d,e)\le V^\sigma\\
                      \omega(e/(d,e))\le\eta S^2}}
          \gamma_d\gamma_e G(d,e)
           \ge\exp\big((\HH(\nu)-o(1))S\big).
\end{equation}
The parity of $\omega(d)$ may be taken constant on the
support.
\end{lem}

\begin{proof}
Normalize the summands in \eqref{eq:resonator} for $z=1$
to a probability on pairs. The choices at the different
primes are independent, with
\[
  \Pp(p\mid d)=\frac{R_p^2+R_p/\sqrt p}{1+R_p^2+2R_p/\sqrt p}.
\]
Thus for each fixed tuple of continuous bounded tests $w$,
\[
    \E\nu_d(w)\longrightarrow\nu(w),\qquad
    \operatorname{Var}(\nu_d(w))\ll_w S^{-2}.
\]
Only the term $R_p^2$ in the numerator contributes to the
limiting mean, since $\sum_p R_p/\sqrt p=O(S)$.
The tests may also include $u$ on $[1,B]$.
As $m_1(\nu_d)=\log d/y$ on this support,
the probability that $d,e\le V^\theta$ and both measures
belong to $\UU$ tends to one.

Partition these indices by the parity of $\omega(d)$
and by $O(y)$ intervals of the indicated form.
For a positive semidefinite form the squared norm of
a sum of $k$ vectors is at most $k$ times the sum of their
squared norms. Thus at least one group retains
$\gg y^{-2}$ times the restricted sum for $z=1$.
Take $\gamma_d=a_d$ on that group and zero elsewhere.
We keep the original normalization. Since $pR_p^2\ll S^2$,
\[
      \log\gamma_d^2
       \le -\log D_0+\omega(d)(\log y+O(1))
\]
on the support, proving \eqref{eq:maxweight}.

Equation \eqref{eq:absolute} follows from \eqref{eq:resonator}.
For \eqref{eq:remote} insert also $(e/(d,e))^{1/(4B)}$
in the unrestricted sum for $z=2$. In its Euler product,
$4R_p$ in the numerator is replaced by
$2(1+p^{1/(4B)})R_p$. The logarithm is $O(y^{1/4}S)=o(y)$.
Divide by $V^{\sigma/(4B)}$. Finally, the terms with
$\omega(e/(d,e))>\eta S^2$ in the sum for $z=1$ cost at
most $2^{-\eta S^2}e^{O(S)}$ by \eqref{eq:absolute}.
This proves \eqref{eq:massgood}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:lower-set} for the matrix]
Multiply all retained indices $d$ by the same admissible
prime $\ell$ in $[0.6V/D_0,0.7V/D_0]$. If necessary for
the prescribed M\"obius sign, use instead a fixed admissible
prime times a prime chosen in the interval divided by the
fixed prime. These choices are possible by \eqref{eq:density},
since $V/D_0\ge V^{1-\theta}$. For large $V$ the fixed
prime lies below $y$ and the large prime exceeds $y^B$.
The new indices are squarefree and belong to $(V/2,V]$.
Their measures have gained mass at most $1/S^2$.
The entries of $G$ are unchanged by the common multiplication,
so \eqref{eq:massgood} proves the assertion.
\end{proof}

\subsect{Keeping many choices of the last prime}
For the comparison of projections take the full set
$\mathcal L_0$ of admissible primes
\[
           0.6 V/D_0\le \ell\le0.7 V/D_0,\qquad
           P=\#\mathcal L_0\asymp V/(D_0 y).
\]
Throughout the next two sections the conductors used in
the construction have the form
\begin{equation}\label{eq:f-ld}
             f=\ell d,\qquad \ell\in\mathcal L_0,\quad\gamma_d>0.
\end{equation}
They lie in $(V/2,V]$, and their two parts can be
recovered from $f$. They are squarefree, coprime to the
fixed $a$, and the number of primitive characters satisfies
\[
        \varphi^*(f)=f\prod_{p\mid f}(1-2/p)\gg f .
\]
Indeed all prime divisors exceed $y$ and their number
is at most $y/\log y$. The same estimate holds for $d$.
The use of many $\ell$ will control the coefficients at a
single $n$, while the bound $d\le V^\theta$ will allow us
to evaluate most quadratic terms by complete periods.

%% file: signs.tex
\section{Realizing the weights in a fixed class}\label{sec:signs}

For the construction we allow
\begin{equation}\label{eq:m-extended}
 V\le M\le V\exp(C S),\qquad N=V^2,\qquad
       F=D=V,\qquad V^{1+\delta}\le Q\le MN
\end{equation}
with $M$ an integer and $C>0$ fixed. This will give
Corollary~\ref{cor:larger} along with the case $M=V$.
Use $Z_q=\sqrt M Q|T_q|/X$ in this section and the next.
We take the full rectangles and $c_q=a\bmod q$.

\subsect{A quadratic estimate before the last prime}
For $(f,a)=1$ write
\begin{equation}\label{eq:R}
  R_f(x)=\sideset{}{^*}\sum_{\psi\bmod f}\overline{\psi(a)}\psi(x)
   =\ind_{(x,f)=1}\sum_{h\mid f}
           \mu(f/h)\varphi(h)\ind_{x\equiv a\bmod h}.
\end{equation}
This is real and multiplicative in $f$. On a prime $p$
it is $p-2$ at $a$, zero at $0$ and $-1$ on the other
residue classes. When $\varphi^*(d)>0$ put
$U_d=R_d/\sqrt{\varphi^*(d)}$ and set
\[
             W(x)=\sum_d\gamma_d U_d(x).
\]
Here and below $d$ in this construction is in the support
of Lemma~\ref{lem:select}. For $l=[d,e]=\lcm(d,e)$ the
complete mean of $U_d U_e$ is zero for $d\ne e$ and is
$\varphi(d)/d$ for $d=e$. Also
\begin{equation}\label{eq:R-abs}
      \frac1l\sum_{x\bmod l}|U_d(x)U_e(x)|
                    \le 2^{\Delta(d,e)}G(d,e).
\end{equation}
Indeed, for a common prime the local mean is $(p-1)/p$,
and for a prime on one side only it is $2\sqrt{p-2}/p$.
If $x=mn$ with one of $m,n$ fixed and the other running
over a complete period, the same bounds hold. A nonunit
fixed argument makes the product vanish.

\begin{lem}\label{lem:pointwise}
There exist deterministic $D_n\ge0$ such that
\[
  \frac1M\sum_{m\sim M}|W(mn)|^2\le 2+D_n,\qquad
                   \frac1N\sum_{n\sim N}D_n\ll V^{-c}
\]
for a fixed $c>0$.
\end{lem}

\begin{proof}
Expand the square. For pairs with $e/(d,e)\le V^\sigma$,
the period $l\le V^{\theta+\sigma}$ is less than $M$
by a power of $V$. Complete periods contribute at most
$\sum\gamma_d^2\le1$. By \eqref{eq:R-abs} and
\eqref{eq:absolute}, all the incomplete periods of these
pairs cost
\[
            \ll V^{\theta+\sigma-1}e^{O(S)}=o(1).
\]
For the other pairs let $D_n$ be the sum of the means over
$m$ of the absolute products with weights $\gamma_d\gamma_e$.
Average this time over $n$ at each fixed $m$. Now
$l\le de\le V^{2\theta}\le N$, so that twice the right
side of \eqref{eq:R-abs} bounds this average. Apply
\eqref{eq:remote}.
\end{proof}

\subsect{Two independent families of signs}
Let $\mathcal P$ be the primes $m\sim M$. Take independent
random signs $x_m$ for $m\in\mathcal P$ and $z_\ell$
for $\ell\in\mathcal L_0$, each uniform on $\{-1,1\}$.
Use
\begin{equation}\label{eq:random}
 \alpha_m=
 \begin{cases}
  x_m,&m\in\mathcal P,\\
  0,&m\notin\mathcal P,
 \end{cases}
 \qquad
 b_n=\frac1{\sqrt{MP}}\sum_{\ell\in\mathcal L_0}
          \sum_{m\in\mathcal P} z_\ell x_m U_\ell(mn)W(mn).
\end{equation}
The real sequence $b$ is a preliminary choice of the
second coefficient. Set $b_n^\circ=b_n\ind_{D_n\le1}$.

\begin{lem}\label{lem:fourier}
For some fixed $c>0$,
\begin{equation}\label{eq:trunc}
 \max_n \E |b_n^\circ|^2\ll y,\qquad
        \frac1N\E\norm{b-b^\circ}_2^2\ll V^{-c}.
\end{equation}
For some fixed $\zeta>0$ the two Fourier sums in
\eqref{eq:smallFT}, with $b^\circ$ in place of $\beta$,
have normalized $L^2$ norms in the signs at most
$V^{-2\zeta}$ at every fixed frequency.
\end{lem}

\begin{proof}
For $v=mn$ we have
\[
           \frac1P\sum_{\ell\in\mathcal L_0}|U_\ell(v)|^2\ll_\theta y .
\]
In fact $v-a\ne0$ for large $V$ and $|v-a|\ll V^4$.
There are only $O_\theta(1)$ prime divisors of $v-a$
in $\mathcal L_0$. Each contributes $O(V/D_0)$,
the others $O(D_0/V)$. By independence in \eqref{eq:random}
and Lemma~\ref{lem:pointwise} we have
$\E |b_n|^2\ll y(2+D_n)$. This proves \eqref{eq:trunc}
after decreasing $c$.

For fixed $m,\ell$ the identity $U_\ell U_d=U_{\ell d}$
gives
\[
 \sum_{n\sim N}|U_\ell(mn)W(mn)|
           \ll N V^{-(1-\theta)/2+o(1)} .
\]
Indeed $\sum_{n\sim N}|R_f(mn)|\ll N\tau(f)$ for $f=\ell d$,
by complete periods and the product of the local absolute
means. Use $\varphi^*(f)\gg V$ and
$\sum\gamma_d\le V^{\theta/2}$. The normalized Fourier
sum of $b$ therefore has $L^2$ norm at most
$V^{-(1-\theta)/2+o(1)}$ by orthogonality of the signs.
Removing $b-b^\circ$ adds $O(V^{-c/2})$ by Cauchy--Schwarz.
For the first sequence the bound $M^{-1/2}$ follows at once.
\end{proof}

\subsect{A coefficient of the discrepancy}
The main term comes from the coefficient of $z_\ell$
in the random variable $T_q(\alpha,b)$.
Write $M_q=\#\{m\in\mathcal P:(m,q)=1\}$.
We have $M_q\gg M/y$ uniformly, since $q\le 2MN$ has
only a bounded number of prime divisors exceeding $M$.

\begin{lem}\label{lem:main-coeff}
For $f=\ell d$ in the sum below let
\[
  L_{q,\ell}
     =\frac{M_q N}{q\sqrt{MP}}
       \sum_{\substack{d\\ \ell d\mid q}}
                b_{q,\ell d}\gamma_d\sqrt{\varphi^*(\ell d)},
\]
where $b_{q,f}$ is the multiplier in \eqref{eq:law}. Then
\begin{equation}\label{eq:L-error}
  \E[z_\ell T_q(\alpha,b)]
        = L_{q,\ell}
             +O\left(\frac{\sqrt M}{Q\sqrt P}
                     V^{(3+\theta)/2+o(1)}\right).
\end{equation}
\end{lem}

\begin{proof}
Suppose first that $(m,q)=1$. By Lemma~\ref{lem:law} and
$F=D=V$, for $(n,q)=1$ we have
\[
    K_q(m,n)=\frac1{\varphi(q)}
          \sum_{\substack{r\mid q\\ r\le V}} b_{q,r} R_r(mn).
\]
Indeed $b_{q,r}=0$ for $r>V$, and $-1\le b_{q,r}\le0$
otherwise. For $r\mid q$ and $f$ as in \eqref{eq:f-ld},
\begin{equation}\label{eq:RR}
 \sum_{\substack{n\sim N\\(n,q)=1}}R_r(mn)R_f(mn)
   =\ind_{r=f} N\frac{\varphi(q)}q\varphi^*(f)
              +O\big(\tau(qf)\,rf\big).
\end{equation}
If $(m,f)>1$, both the sum and the main term vanish.
Otherwise the complete mean modulo $[q,f]$ follows by
orthogonality of characters on its units. Distinct primitive
characters are distinct there. The density of units matters
only for $r=f$, so $f\mid q$ in the main term.
For the error expand the two divisor sums in \eqref{eq:R}.
A pair $h\mid r$, $j\mid f$ imposes one progression modulo
$[h,j]$, subject to coprimality to $[q,f]$.
Inclusion-exclusion gives a counting error $O(\tau(qf))$
before the weights. Now use $\sum_{h\mid r}\varphi(h)=r$
and the corresponding identity for $f$.

The average over $x_m$ identifies the first variable in
the discrepancy with the index in \eqref{eq:random}.
Equation \eqref{eq:RR} then gives the displayed main term.
For its error use $q/\varphi(q)\ll\log(2q)$, $r\le V$,
$f/\sqrt{\varphi^*(f)}\ll\sqrt V$, $\sum\gamma_d\le V^{\theta/2}$
and the elementary bound $\tau(j)=V^{o(1)}$ for
$j\le V^6$. The result is the error in \eqref{eq:L-error}.

For $(m,q)>1$ the multiplicative kernel vanishes.
The sum over all additive frequencies also vanishes.
For $(n,q)=1$ and $d'\mid q$ we have
$c_{d'}(a/n-m)=c_{d'}(a-mn)$ by permuting the units
in the Ramanujan sum. Thus the kernel of the difference is
\[
            \frac1q\sum_{\substack{d'\mid q\\d'\le V}}
                                    c_{d'}(a-mn).
\]
Its absolute value is at most $V^{1+o(1)}/Q$. There
are $O(1)$ such $m$ in $\mathcal P$. The absolute
sum in the proof of Lemma~\ref{lem:fourier} bounds their
contribution to the expectation by
\[
    \ll \frac{V^{1+o(1)}}{Q\sqrt{MP}}N V^{-(1-\theta)/2},
\]
which suffices since $N/M\le V$. In all cases a nonunit
$n$ has zero contribution.
\end{proof}

The use of primes in \eqref{eq:random} prevents a
cancellation that would arise from identifying all the
indices $m$. In fact, for $f$ as in \eqref{eq:f-ld},
\begin{equation}\label{eq:m-cancel}
 \frac1{[q,f]}\sum_{n\bmod [q,f]} K_q(m,n)R_f(mn)
   =\frac{\varphi^*(f)}q\,\ind_{f\mid q}\ind_{(m,f)=1}
       \left(\frac{\varphi(q) f}{q\varphi(f)}-\ind_{(m,q)=1}\right).
\end{equation}
Indeed, write $K_q$ as the low additive part less the
low conductor part. Orthogonality gives the latter
contribution. In the former, expand
$c_d(a-mn)=\sum_{h\mid d}h\mu(d/h)\ind_{mn\equiv a\bmod h}$.
A condition modulo $h$ can see a primitive character of
conductor $f$ only if $f\mid h$. Since $f>V/2$, only
$f=h=d$ remains. This gives \eqref{eq:m-cancel}, whose
right side has mean zero over $m\bmod q$.

\subsect{The moduli for the main term}
Define
\[
             A_q=\frac{M Q^2}{X^2}\sum_{\ell\in\mathcal L_0}|L_{q,\ell}|^2 .
\]
On the admissible moduli, with any of the restrictions in
Theorem~\ref{th:variational}, we have
\begin{align}
  \av{A_q\ind_{\nu_q\in\mathcal O}}
       &\ge\exp\big((\HH(\nu)-o(1))S\big),\label{eq:Amean}\\
  \max_q A_q
       &\le\exp\big((|\nu|+\eta+o(1))y\big).              \label{eq:Amax}
\end{align}
For the maximum, use $\varphi^*(f)\le V$ and
$M_q\le M$ in the definition, obtaining
\[
    A_q\ll\frac VP\sum_\ell
           \left(\sum_{\ell d\mid q}\gamma_d\right)^2
            \le\frac VP\tau(q)^2\max_d\gamma_d^2 .
\]
Use \eqref{eq:maxweight} and $P\asymp V/(D_0 y)$.
For the mean, fix two distinct admissible primes $p_0,p_1$
coprime to $a$. If $p_0\mid q$ then $b_{q,f}\le-1/p_0$
for all $f=\ell d$ dividing $q$ and $V$ sufficiently large.
Indeed $p_0\nmid f$ and the selection of $p_0$ in
Lemma~\ref{lem:law} gives a denominator greater than $V$.
All terms have the same sign. Hence the mean is at least
a constant times
\begin{equation}\label{eq:cross}
    \frac{V}{P Q y^2}\sum_{\ell}
       \sum_{\substack{q\sim Q,\ q\in\Qcal\\p_0\mid q,\ \nu_q\in\mathcal O}}
                         \left(\sum_{\ell d\mid q}\gamma_d\right)^2 .
\end{equation}
For each pair in \eqref{eq:massgood} take moduli
\begin{equation}\label{eq:chosen-q}
              q=p_0 p_1^i\ell[d,e]s,\qquad i\in\{0,1\}
\end{equation}
with $s$ a large admissible prime. Choose $i$ to give
the required M\"obius sign. This is possible since
$\ell[d,e]\le V^{1+\sigma}$, so $s\gg V^{\delta-\sigma}$.
Excluding a collision with $\ell$ and with the other factors,
there are $\gg Q/(\ell[d,e]y)$ choices by \eqref{eq:density},
uniformly for the pairs considered. The moduli are
squarefree and coprime to $a$ for large $V$.
The measure $\nu_q-\nu_d$ is positive with mass at most
$\eta+2/S^2$, by \eqref{eq:massgood}. The fixed primes
lie below $y$. Thus $\nu_q\in\mathcal O$.
Since $V/(\ell[d,e])\ge G(d,e)$, expansion of the square
in \eqref{eq:cross} and \eqref{eq:massgood} give
\eqref{eq:Amean}.

%% file: transition.tex
\section{From the random coefficients to signs}\label{sec:transition}

We give the transfer to bounded coefficients for all
$1\le p\le2$. This also proves the lower bound for fixed
$p<2$ in Theorem~\ref{th:transition}. The averages in this
section may be restricted to $\nu_q\in\mathcal O$. We keep
the normalization $1/Q$ when imposing this restriction.

\begin{lem}\label{lem:transfer}
With $A_q$ as in Section~\ref{sec:signs}, put
$D_p=\av{A_q^{p/2}}^{1/p}$. Suppose $D_p\ge e^{-O(S)}$.
Then there are two common sequences in either sign class
with
\[
             \av{Z_q^p}^{1/p}\gg y^{-2}D_p .
\]
They may be taken to satisfy \eqref{eq:smallFT} with
$V^{-c}$ on the right, for some $c>0$ depending on the
fixed construction parameters.
\end{lem}

\begin{proof}
Use the norm of order $p$ on the product of the measure on
moduli and the probability of the signs in \eqref{eq:random}.
For fixed $q$, the random variable $T_q(\alpha,b)$ is a
real polynomial of degree at most three in the signs.
Its $L^p$ norm is bounded below by an absolute constant
times its $L^2$ norm. Indeed a polynomial $Y$ of degree
at most $d$ satisfies $\norm Y_4\le 3^{d/2}\norm Y_2$.
To see this, write $Y=U+xW$ in the last sign. Its
conditional fourth moment is bounded by
$(|U|^2+3|W|^2)^2$. Take the norm of order two and
induct on the number of signs using degrees $d,d-1$.
Now interpolate between 1 and 4.

For each $q$, Bessel's inequality bounds the $L^2$ norm
below by the Euclidean norm of the coefficients in
\eqref{eq:L-error}. The mean of their squared errors,
summed over $\ell$ and with the factor $M Q^2/X^2$, is
\[
        \ll V^{\theta-1+o(1)} .
\]
It follows from the triangle inequality that the product
norm of $\sqrt M Q T_q(\alpha,b)/X$ is
$\gg D_p$, since $D_p$ is larger than any fixed negative
power of $V$ for $V$ sufficiently large.

By \eqref{eq:uniform}, \eqref{eq:trunc}, homogeneity in
the second sequence and $M/V\le e^{C S}$,
\[
 \E\av{\frac{M Q^2}{X^2}|T_q(\alpha,b-b^\circ)|^2}
         \ll e^{O(S)} V^{-c}
\]
for a fixed $c>0$. This also controls the norm of order
$p$ by H\"older's inequality. We may thus replace $b$
by $b^\circ$.

For a bilinear sum $Y=\sum a_{m,\ell}x_m z_\ell$ we have
$\norm Y_{2r}\ll r\norm Y_2$ for $r\ge1$ by two applications
of Khintchine's inequality with the triangle inequality
in $L^r$ for the sum of squares. A linear sum costs only
$O(\sqrt r)$. These estimates hold for complex coefficients
by taking real and imaginary parts. For instance, the linear
estimate follows by integrating the bound
$2\exp(-u^2/(2\sum a_m^2))$ for the two-sided tail at
$u$ with real coefficients, obtained from
$\cosh v\le\exp(v^2/2)$.

Choose $r=\lceil 200y\rceil$. Use Markov's inequality at
a sufficiently large constant times these bounds and take
a union over $n$ and a frequency grid of mesh $V^{-20}$
on $[0,1]$. Periodicity suffices for all real frequencies.
By Lemma~\ref{lem:fourier}, except with probability
$O(V^{-100})$,
\begin{equation}\label{eq:good}
 \max_n |b_n^\circ|\le y^2,\qquad
 \max\left(\sup_\xi\frac1M\abs{\sum_m\alpha_m e(m\xi)},
           \sup_\xi\frac1N\abs{\sum_n b_n^\circ e(n\xi)}
          \right)\le V^{-\zeta}.
\end{equation}
We may decrease $\zeta$ to absorb the factors polynomial
in $y$. On the good event for the grid the coefficient
bounds give derivatives $O((M^2+N^2)y^2)$ even before normalization,
so the grid suffices.

The exceptional event contributes negligibly to the
$p$th moment. In fact $|U_f|\le\sqrt f$ and
$\sum\gamma_d\le\sqrt V$ give $|b_n^\circ|\le V^3$
without exceptions for large $V$. The kernel has absolute
value at most 3. Thus
$\sqrt M Q|T_q(\alpha,b^\circ)|/X\ll V^8$.
Fix a realization satisfying \eqref{eq:good} with normalized
$p$ norm $\gg D_p$, and divide $b^\circ$ by $y^2$.

Replace each entry of the resulting sequence by an
independent sign having that entry as mean. If signs on
all $m$ are required, replace each zero of the first
sequence by an independent sign of mean zero. These
operations preserve the expectation of the bilinear sum
for every $q$, so by convexity the expected $p$th power
of the norm does not decrease. By Hoeffding's inequality
on the same grid the Fourier sums change by $O(y\sqrt M)$
and $O(y\sqrt N)$, respectively, except with probability
$O(V^{-100})$. Again the exceptional contribution is
negligible, and a realization as required exists.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:variational}]
For $p=p_t$, the estimates \eqref{eq:Amean}--\eqref{eq:Amax}
give
\begin{align*}
  \av{A_q^{p/2}}^{2/p}
   &\ge\av{A_q}^{2/p}(\max A_q)^{1-2/p}\\
   &\ge\exp\big((\HH(\nu)-t(|\nu|+\eta)-o(1))S\big).
\end{align*}
Indeed $2/p-1=t/H$ and $y/H=S$. Apply
Lemma~\ref{lem:transfer} and let $\eta$ go to zero
after the lower limit in $V$. This proves
\eqref{eq:lower-set} for the data in \eqref{eq:simple}
and hence for the full open set by approximation.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{th:transition} and
Corollary~\ref{cor:larger}]
The estimate \eqref{eq:near-two} follows from
Theorem~\ref{th:variational} and \eqref{eq:maximizers}.
The lower bound for $t=0$ was proved with the normalization
$\sqrt M Q/X$ throughout \eqref{eq:m-extended}. It gives
$M\mathcal E_2^2\ge\exp((2-o(1))S)$ there. At the value of
$M$ in Corollary~\ref{cor:larger}, $\mathcal T\asymp 1/V$,
which proves the corollary.

For $1\le p<2$ fixed, the upper bound follows from
\eqref{eq:first}. For the lower bound take the zero measures
in \eqref{eq:simple}, so $\gamma_1=1$ and all other
coefficients vanish. Here $\ell$ ranges over the primes
in $[0.6 V,0.7 V]$. Equation \eqref{eq:cross} with
\eqref{eq:chosen-q} gives $\av A\gg y^{-3}$, and
$\max A_q\ll y$ since $q\le2V^3$ has a bounded number
of such prime factors. Thus
$\av{A_q^{p/2}}^{2/p}\gg_p y^{-O_p(1)}$, and
Lemma~\ref{lem:transfer} completes the proof.
\end{proof}

\subsect{Counting prime factors without recording their sizes}
Return to \eqref{eq:boundary} and its normalization,
with all primes in one set. Write
$h(q)=S^{-2}\sum_{p>y}v_p(q)$.
For $0<h<1$ define the local exponent by restricting
$\mathcal M_2$ to $|h(q)-h|<\eta$, taking the logarithm
of its supremum divided by $S$, and sending $V$ to infinity
before $\eta$ decreases to zero.

\begin{cor}\label{cor:profile}
Upper and lower limits give the same local exponent $P(h)$.
With the notation of \eqref{eq:phi}, it has the parametrization
\[
  h=h_t=\int_1^\infty\frac{\dd u}{u(\lambda_t u+t)^2},\qquad
          P(h_t)=2 I_t,\qquad -\infty<t<\infty .
\]
In particular $P(1-h)=P(h)$ and
$P(h)=2-3(h-1/2)^2+O((h-1/2)^4)$ near $1/2$.
\end{cor}

\begin{proof}
By compactness and upper semicontinuity the exponent is
$\max\{\HH(\nu):\nu\in\KK,\ |\nu|=h\}$, using the two
bounds in Theorem~\ref{th:variational}. For $t$ real the
square completion \eqref{eq:deficit} still applies with
$z=\lambda_t$ since $\lambda_t u+t>0$ for $u\ge1$.
It follows that the exponent at $h_t$ is
$\Phi(t)+th_t=2I_t$, since $I_t=\lambda_t+th_t$.

To check the parametrization, $\Phi(t)$ is the minimum over
$z>\max(0,-t)$ of $z+\int_1^\infty\dd u/(u(zu+t))$.
The derivative in $z$ is $1-1/(z(z+t))$.
The Hessian in $(z,t)$ is positive definite, as seen by
integrating $2(cu+d)^2/(u(zu+t)^3)$ for a direction $(c,d)$.
Thus $h_t=-\Phi'(t)$ decreases strictly from 1 to 0,
the endpoint limits following from $th_t=I_t-\lambda_t$.
Write $t=2\sinh v$. Then $\lambda_t=e^{-v}$,
$I_t=v/\sinh v$ and $h_{-t}=1-h_t$.
Expanding at $v=0$ gives $h_t=1/2-v/3+O(v^3)$
and the stated formula.
\end{proof}

%% file: polynomials.tex
\section{Bounded ratio multiplicities}\label{sec:polynomial}

In Section~\ref{sec:selection} we had the freedom to multiply
many indices by the same prime. Here we consider an arithmetic
restriction on the ratios of the indices. Even the restriction
to a single dyadic interval of values of $n(n+1)$ will keep
the norm bounded. Every prime divides some value of this
polynomial.

\subsect{Two sets of indices}
For a positive rational $z=a/b$ in lowest terms let
$\mathfrak h(z)=\max(a,b)$. If $u,v$ are positive integers,
then
\[
           \frac1{\mathfrak h(v/u)}=\frac{(v,u)}{\max(v,u)}.
\]
Let $\Acal$ be a finite set of positive rationals. A bound
$D_0\ge1$ for its ratio multiplicities means that
\begin{equation}\label{eq:multiplicity}
  \#\{(u,w)\in\Acal^2:u/w=z\}\le D_0\qquad (z\ne1).
\end{equation}
For $D_0=1$ the set is multiplicatively Sidon.
Bloom and Walker \cite[Theorem~2]{BW} bound GCD sums
using weighted multiplicative energy. At the critical
exponent their estimate also involves the $\ell^1$ norm
of the weights. Green and Walker \cite[Theorem~1.1]{GW}
bound the proportion of pairs with a large GCD in two
dyadic sets of integers. In \eqref{eq:multiplicity} we
bound each nontrivial ratio multiplicity separately.
We use this condition twice, first at a single center
and then in a count of common neighbors.

\begin{thm}\label{th:ratios}
Suppose \eqref{eq:multiplicity} holds. For two subsets
$\mathcal I,\mathcal J$ of $\Acal$ of sizes $I\ge J\ge1$,
\begin{equation}\label{eq:cross-ratios}
    \sum_{v\in\mathcal I}\sum_{u\in\mathcal J}
      \frac1{\mathfrak h(v/u)}
                   \ll \sqrt{D_0}\,I^{2/5}J^{3/5}.
\end{equation}
The matrix $(1/\mathfrak h(v/u))_{u,v\in\Acal}$ has
operator norm $\ll\sqrt{D_0}$ on $\ell^2$. If the indices
are integers in $[U,CU]$, $C\ge1$, then
\begin{equation}\label{eq:ratio-norm}
                \norm G_{2\to2}\ll\sqrt{CD_0}.
\end{equation}
All implied constants are absolute.
\end{thm}

In \eqref{eq:ratio-norm} the size condition matters.
On the primes up to $X$ the ratio bound holds with
$D_0=1$, yet $G(p,q)=1/\sqrt{pq}$ for distinct primes.
Testing on $x_p=1/\sqrt p$ shows that the norm is at
least of order $\log\log X$.

\begin{proof}
Fix $t>0$. The number of elements of $\Acal$ of the form
$th/s$ for positive integers $h\le L$ and $s\le R$ is
\begin{equation}\label{eq:one-centre}
                    \ll L+R+\sqrt{D_0}(LR)^{3/4}.
\end{equation}
Use the reduced representation of each $h/s$. Two distinct
denominators have at most $D_0$ common numerators, since
each gives a distinct ordered pair of fixed ratio other
than $1$. Thus if $d_h$ is the number of denominators at
$h$, then $\sum_h d_h(d_h-1)\le D_0R^2$. Cauchy--Schwarz
gives $\sum_h d_h\ll L+\sqrt{D_0 L}\,R$. Use this for
$L\ge R$ and interchange the roles for $L<R$. This is
the two-vertex case of the counting argument of
K\H{o}v\'ari, S\'os and Tur\'an~\cite{KST}.

We count $v\in\Acal$ with both $\mathfrak h(v/u)\le K$
and $\mathfrak h(v/w)\le K$ for a fixed pair $u\ne w$
and $K\ge1$. Write $u=tA,w=tB$ with $(A,B)=1$.
Write $v/t=r/s$ in lowest terms and put
\[
 a=(r,A),\quad b=(r,B),\quad c=A/a,\quad d=B/b,
                         \quad h=r/(ab).
\]
Since $(a,b)=1$, the last number is an integer.
The reduced ratios are $bh/(cs)$ and $ah/(ds)$.
Consequently
\begin{equation}\label{eq:pair-box}
      v=tab\,h/s,\qquad
      h\le\frac{K}{\max(a,b)},\qquad
      s\le\frac{K}{\max(c,d)} .
\end{equation}
For each decomposition $A=ac$, $B=bd$ apply
\eqref{eq:one-centre} with center $tab$. We may take
all four factors at most $K$. With
\[
                F_K(A)=\sum_{\substack{ac=A\\c\le K}}a^{-1/2},
\]
this bounds the number of common neighbors by
$\ll\sqrt{D_0}\,\Psi_K(A,B)$, where
\[
    \Psi_K(A,B)=K F_K(A)F_K(B)
        +K^{3/2}\frac{\tau(A)\tau(B)}{(AB)^{3/8}}.
\]
Indeed, replace each maximum in \eqref{eq:pair-box} by
the geometric mean. The two linear terms give the same
bound, and $LR\le K^2/\sqrt{AB}$ for the two side lengths.

The key estimate is
\begin{equation}\label{eq:box-fourth}
                      \sum_{A,B\ge1}\Psi_K(A,B)^4\ll K^6 .
\end{equation}
For the second term use $\sum_n\tau(n)^4/n^{3/2}<\infty$.
For the first we have, summing over four positive integers,
\begin{align*}
 \sum_{A\ge1}F_K(A)^4
  &\le K\sum_{a_1,\ldots,a_4}
    \frac{\min_i a_i}{[a_1,\ldots,a_4]\sqrt{a_1a_2a_3a_4}}\\
  &\le K\sum_{a_1,\ldots,a_4}
    \frac{1}{[a_1,\ldots,a_4](a_1a_2a_3a_4)^{1/4}}\ll K.
\end{align*}
Indeed $[a_1,\ldots,a_4]\mid A$ and $A\le K\min_i a_i$. In the last Euler product
the exponents of maximum $m\ge1$ at $p$ contribute at most
$(m+1)^4p^{-5m/4}$, giving convergence.

Let $E_K$ be the number of ordered pairs in
$\mathcal I\times\mathcal J$ with $v\ne u$ and
$\mathfrak h(v/u)\le K$. There are at most $K^2$
possible ratios, and \eqref{eq:one-centre} applies
at each $u$. Thus
\[
             E_K\le D_0K^2,\qquad
             E_K\ll\sqrt{D_0}\,J K^{3/2}.
\]
Square the degrees at the $v$ and sum. The diagonal
gives $E_K$. For $u\ne w$ use the bound for common
neighbors and apply H\"older's inequality to the
$J(J-1)$ ordered pairs. Each reduced ratio $A/B$
occurs at most $D_0$ times. By \eqref{eq:box-fourth},
\[
  \frac{E_K^2}{I}
   \le E_K+O\!\left(\sqrt{D_0}\,J^{3/2}(D_0 K^6)^{1/4}\right)
   \ll D_0^{3/4}J^{3/2}K^{3/2}.
\]
Hence $E_K\ll\min(D_0K^2,D_0^{3/8} I^{1/2} J^{3/4}K^{3/4})$.
Sum $E_K/K$ over powers of two $K\ge1$,
splitting at $D_0^{-1/2} I^{2/5} J^{3/5}$.
The two geometric series give \eqref{eq:cross-ratios},
also when the splitting point is below $1$. The diagonal
adds at most $J$.

For the norm, arrange the absolute values of the
coefficients of a vector $x$ in decreasing order.
In the block of ranks $[2^i,2^{i+1})$ let $b_i$ be
$2^{i/2}$ times the largest coefficient. Then
$\sum_i b_i^2\ll\norm x_2^2$ by comparison to the
preceding block. Equation \eqref{eq:cross-ratios} bounds
the cost of blocks $i,j$ in the quadratic form by
\[
                \ll\sqrt{D_0}\,b_i b_j\,2^{-|i-j|/10}.
\]
The right side of \eqref{eq:cross-ratios} increases with
each size, so the bound includes the final incomplete
block. Summing proves the norm bound. The two kernels
differ by a factor at most $\sqrt C$ on $[U,CU]$.
\end{proof}

\subsect{Polynomial values}
Wang and Xu \cite[Theorem~1.1]{WX} count equal products
of polynomial values, summing over the possible ratios.
For quadruples whose product is a square, see
de la Bret\`eche, Wang and Xu~\cite{BWX}. In
\cite[Lemma~4.2]{Growing} the author counts pairs of
polynomial values with ratios of small height by excluding
affine components and counting lattice points on arcs.
Here a shift of the argument gives a uniform bound for
each fixed nontrivial ratio, of arbitrary height, on a
single dyadic interval.

For two positive integers write $v/u=a/b$ in lowest terms
and set
\[
       G_A(u,v)=\frac{\tau(a)^A\tau(b)^A}{\sqrt{ab}},
                               \qquad A\ge0 .
\]
Thus $G_0=G$.

\begin{thm}\label{th:poly}
Let $P$ be an integer polynomial of degree $r\ge2$ with
positive leading coefficient and at least two distinct
complex roots.
On the indices $P(n)$ for $Y<n\le2Y$, for all large $Y$,
\begin{equation}\label{eq:Ggeneral}
       \norm{G}_{2\to2}\ll_P1,\qquad
       \norm{G_A}_{2\to2}\ll_{P,A}(\log Y)^{C_A}\quad (A>0).
\end{equation}
These bounds still hold for any subset of the indices
divided by any common divisor.
\end{thm}

For instance, expanding the greatest common divisor,
we have for all complex coefficients
\begin{equation}\label{eq:n2}
   \sum_{d\ge1}\varphi(d)
      \abs{\sum_{\substack{n\sim Y\\d\mid n^2+1}}
                      \frac{x_n}{\sqrt{n^2+1}}}^2
                 \ll\sum_{n\sim Y}|x_n|^2 .
\end{equation}
The diagonal contribution gives the correct order.
The norm of the off-diagonal part need not tend to zero.
For $m+n\sqrt2=(3+2\sqrt2)^j$ we have
$m^2+1=2(n^2+1)$, so the two indices contribute an
off-diagonal entry $1/\sqrt2$. For all sufficiently
large $j$, both arguments occur on the dyad $Y=0.9n$.

\begin{lem}\label{lem:ratio}
For $P$ as in Theorem~\ref{th:poly}, uniformly in $w>0$,
$w\ne1$, the number of ordered pairs $m,n\sim Y$ with
$P(m)/P(n)=w$ is $O_P(1)$.
\end{lem}

\begin{proof}
For $P(T)=T^2+1$ an elementary argument gives uniqueness
on the entire dyad. Indeed
\[
        mn+1\le \sqrt{(m^2+1)(n^2+1)}<mn+2
\]
since $2\le m/n+n/m\le5/2$. The integer part recovers
$mn+1$. Equal products yield equal $mn$ and equal
$m^2+n^2$, hence the same unordered pair. Apply this
observation to the cross products of equal ratios.

In general let $c$ be the leading coefficient of $P$
and let $\gamma$ be its coefficient of degree $r-1$
divided by $rc$. For large $x$ put
$F(x)=(P(x)/c)^{1/r}=x+\gamma+E(x)$.
On the dyad we have $E(x)=O_P(Y^{-1})$ and
$E'(x)=O_P(Y^{-2})$ by expansion at infinity. Thus
\[
             F(x)F(y)-(x+\gamma)(y+\gamma)
\]
has both first derivatives $O_P(1/Y)$ on the square.
Differences of products $(m+\gamma)(n+\gamma)$ of
shifted integers belong to $D^{-1}\Z$, with $D$ the
denominator of $\gamma$.

Partition the square into $O_P(1)$ rectangles of
side lengths at most $c_P Y$ with $c_P$ sufficiently
small. Two solutions $(m_i,n_i)$ in a rectangle give
$F(m_1)F(n_2)=F(m_2)F(n_1)$. The corresponding shifted
products differ by less than $1/D$ and so are equal.
Thus $m_i+\gamma=v(n_i+\gamma)$ for some $v>0$,
$v\ne1$, common to the two solutions.

Put $P_0(x)=P(x-\gamma)$. The rational function
$xP_0'(x)/P_0(x)$ is nonconstant by the exclusion of
shifted monomials. Thus it is strictly monotone on a fixed
half-line. Taking a logarithmic derivative, we see that
$P_0(vx)/P_0(x)$ is strictly monotone where both $x$ and
$vx$ belong to that half-line. This gives $n_1=n_2$,
then $m_1=m_2$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:Ggeneral}]
The values are distinct and in a bounded ratio for all
large $Y$. Apply Theorem~\ref{th:ratios} and
Lemma~\ref{lem:ratio} to obtain the first bound.
For the second bound, the diagonal is the identity.
For pairs in the lemma
the reduced ratio $a/b$ satisfies $a\asymp_P b$.
The squared Hilbert--Schmidt norm off the diagonal is
therefore at most
\begin{equation}\label{eq:hs-ratio}
    \ll_P\sum_{\substack{K\le C_P Y^r\\K\ {\rm dyadic}}}
         \left(\sum_{a\asymp_P K}\frac{\tau(a)^{2A}}a\right)^2.
\end{equation}
This proves the claim by the divisor moment bounds.
For $A=0$ this argument alone would give a loss of
$\sqrt{\log Y}$. The root condition is used to prove
\eqref{eq:multiplicity}. The argument makes no assertion
about the norm for shifted monomials.
\end{proof}

\subsect{Application to the cutoffs}
Let $\Qcal$ be a set of moduli $q\sim Q$ and $\ff$ a set of
conductors. Write $T_q[\ff]$ for the sum in the blocks of
Section~\ref{sec:projections} in which we keep only $f\in\ff$.
For all conductors this gives $T_q$.

\begin{prop}\label{pr:poly-block}
In addition to \eqref{eq:norms} assume that
\begin{equation}\label{eq:div-norm}
                \sum_n\tau(n)|\beta_n|^2\ll N\LL^B
\end{equation}
for fixed $B$. Suppose that each ratio other than $1$
has bounded multiplicity among the moduli in $\Qcal$,
or that it has uniformly bounded multiplicity in each
dyad of $\ff$. Then for all lengths
\begin{equation}\label{eq:poly-block}
       \frac Q{X^2}\sum_{q\in\Qcal}|T_q[\ff]|^2
                      \ll_* \mathcal T+1/M .
\end{equation}
\end{prop}

For example, one can take the moduli, or the conductors,
of the form $n^2+1$ and use arbitrary sequences of signs.
The normalization on the left still refers to all the
moduli in the original dyad. This application uses
\eqref{eq:hs-ratio} with divisor weights. The theorem on
bounded ratio multiplicities removes the logarithmic loss
for the unweighted matrix itself.

\begin{proof}
Work at a single depth in the region decomposition.
In a block $f\sim R,d\sim Y$, apply the triangle inequality
over $f$. For a fixed $f\mid q$, let $s=q/f$. There
are at most $\tau(s)$ denominators with $f\mid d\mid q$.
Using \eqref{eq:grid} separately for these denominators in
\eqref{eq:block} with $W=1$ gives a bound for this $f$ of
\[
      \ll_* \frac1Q\sqrt{\frac RY M(M+Y)}\,\tau(s)B_q(f).
\]
Removing the condition $(n,s)=1$ by inclusion-exclusion
in $B_q(f)$ and using Cauchy--Schwarz on at most $\tau(s)$
divisors gives
\[
          B_q(f)^2\ll_* \tau(s)b_f^2,\qquad
 b_f^2=\sum_{g\le2N}\sum_I\sideset{}{^*}\sum_{\psi\bmod f}
       \abs{\sum_{\substack{n\in I\\g\mid n}}\beta_n\psi(n)}^2.
\]
Here $I$ runs through all nodes of the fixed binary tree
for $n$, by the last argument of Section~\ref{sec:projections}.
In particular $b_f$ is independent of $q$.
Apply \eqref{eq:primitive} for each $I,g$ with $w=1$.
At a given depth the squared coefficient norms sum to
the left side of \eqref{eq:div-norm}, giving
\[
                     \sum_{f\sim R}b_f^2\ll_* N(N+R^2).
\]
It remains to show that the matrix
$W_{q,f}=\ind_{f\mid q}\tau(q/f)^2$, for $q\in\Qcal$,
$f\in\ff$ and $f\sim R$, satisfies
\[
                     \norm W_{2\to2}^2\ll_* Q/R .
\]
Indeed the power $2$ dominates the $3/2$ above.
The normalized squared block norm in \eqref{eq:poly-block}
is then $\ll_*(1/Y+1/M)(1+R^2/N)$ and \eqref{eq:dyads}
concludes the proof after summation.

For $q/q'=a/b$ in lowest terms, put $l=(q,q')$. Writing
$u=l/f$ and enlarging to all integers $u\le l/R$ gives
\[
 (WW^*)_{q,q'}\le \tau(a)^2\tau(b)^2
            \sum_{u\le l/R}\tau(u)^4\ll_* (Q/R)G_2(q,q').
\]
For $f/f'=a/b$ in lowest terms instead, write
$q=\lcm(f,f')u$ to get
\[
 (W^*W)_{f,f'}\le \tau(a)^2\tau(b)^2
         \sum_{u\le2Q/\lcm(f,f')}\tau(u)^4
                 \ll_* (Q/R)G_2(f,f').
\]
The bound \eqref{eq:hs-ratio} uses only bounded ratio
multiplicities and comparable sizes, with all indices
here at most $2X$. By positivity either of the two bounds
suffices.
\end{proof}

%% file: examples.tex
\section{Examples for arbitrary lengths}\label{sec:examples}

We finish the proof of Theorem~\ref{th:comparison} by giving
three examples in the general class. In each we use full
rectangles and allow the class and the first coefficient
sequence to vary with $q$.

\subsect{Keeping a positive proportion of units}
Fix a sufficiently large absolute constant $Z$. Say that
$s$ is good if
\begin{equation}\label{eq:good-div}
       \sum_{\substack{\ell\mid s,\ \ell>Z\\\ell\ {\rm prime}}}
                          1/\ell\le 1000/Z .
\end{equation}
For $S_0\ge1/2$ at most $S_0/500$ integers $s\sim S_0$
fail this condition. Indeed the sum of the left side over
this range is at most $2S_0\sum_{j>Z}j^{-2}$ for integral $Z$.
We may also exclude multiples of a prescribed prime
greater than $Z$ at a cost of at most $2S_0/Z$ integers.
There are at least $S_0/2$ integers in the dyad.

If $q=2rs$ with $r,s$ good, then $\rho_q=\varphi(q)/q\gg1$,
and for any sufficiently large real $J$,
\begin{equation}\label{eq:units}
                  \#\{j\sim J:(j,q)=1\}\gg J.
\end{equation}
First remove multiples of all primes up to $Z$.
The remaining proportion is $\gg Z^{-1/2}$, up to a
counting error $O_Z(1)$ in the number of integers.
For this weak lower bound replace the odd primes in the
product by all odd integers from $3$ to $Z$ and take
logarithms. The other primes dividing $q$ remove at most
$4000J/Z$ integers by \eqref{eq:good-div}. This proves
\eqref{eq:units}, and the same argument gives the claim
for $\rho_q$.

\subsect{The term $1/L$}
For sufficiently large $L$, choose an odd prime $p\asymp L$
as follows, using the prime number theorem.
If $F<3D/4$, take $F<p\le4F/3$. Otherwise take
$D/2<p\le3D/4$. We have $p\le U\le Q$ and
\[
             |b_{q,p}|\ge\rho_q/2\qquad (2p\mid q)
\]
in \eqref{eq:law}. In the first case use the mass at $p$,
and in the second use the event of selecting the factor $2$.

Let $\psi$ be primitive modulo $p$ and take
\[
   \beta_n=\tfrac12\overline{\psi(n)},\qquad
   \alpha_{q,m}=\tfrac12\overline{\psi(m)}\ind_{(m,q)=1}.
\]
The factors $1/2$ ensure \eqref{eq:norms} for real lengths.
Consider $q=2ps$ with $s\sim Q/(2p)$ good. There are
$\gg Q/p$ such moduli. By \eqref{eq:law}, as a function
of the reduced class, $T_q$ has a character coefficient
of absolute value
\[
       \frac{|b_{q,p}|}{4\varphi(q)}
          \#\{m\sim M:(m,q)=1\}\,\#\{n\sim N:(n,q)=1\}
                  \gg X/Q .
\]
Thus some class attains at least this size. We conclude
that $\sup\mathcal E_2^2\gg1/L$.

\subsect{Many conductors near $U$}
Take an odd prime $n_0\sim N$ exceeding $Z$ and put
$\beta_n=\sqrt N\ind_{n=n_0}$. Use representations
\begin{equation}\label{eq:rep}
  q=2rs\sim Q,\qquad U/2<r\le U,\qquad
  r\text{ odd and squarefree},\qquad (q,n_0)=1
\end{equation}
with both $r,s$ good. If $k_q$ counts them, then
$\sum_{q\sim Q}k_q\gg Q$. Indeed the number of odd
integers in the interval for $r$ divisible by an odd
prime square is at most
\[
            \frac U2\sum_{j\ge3}\frac1{j^2}+O(\sqrt U).
\]
Here the sum is less than $0.4$. Thus $\gg U$ choices
of $r$ remain even after imposing goodness and
coprimality with $n_0$. For each of them we have
$\gg Q/r$ choices of $s$ by $Q/(2r)\ge1/2$.

For each such $r$, the number of primitive characters
of conductor $r$ satisfies
\[
       \varphi^*(r)=\prod_{\ell\mid r,\ \ell\ {\rm prime}}(\ell-2)
                    \gg U
\]
by separating off the primes up to $Z$ and applying
\eqref{eq:good-div}. We also have $|b_{q,r}|\gg1$.
For $r\le F$ use $2r>D$ and the selection of $2$
in \eqref{eq:law}. For $r>F$ we have $r\le D=U$
and can use the mass at $r$.

\subsect{The term $U/N$}
For each $m$ coprime to $q$, averaging over the reduced
class gives
\[
 \E_{c_q}|K_q(m,n_0)|^2
       =\frac1{\varphi(q)^2}\sum_{\chi\bmod q}|b_{q,f_\chi}|^2
          \gg \frac{k_q U}{Q^2} .
\]
The conductors in \eqref{eq:rep} are distinct for a given $q$.
Choose a class attaining at least the average after summing
over $m$ coprime to $q$. On these $m$ choose $\alpha_q$
proportional to the conjugate kernel with norm $\sqrt M$,
taking zero on the other $m$. By \eqref{eq:units},
$|T_q|^2\gg M^2N k_q U/Q^2$ on the support of $k_q$.
Summing gives $\sup\mathcal E_2^2\gg U/N$.

\subsect{The term $U^2/X$}
Take $\alpha_{q,m}=\sqrt M\ind_{m=m_0}$.
If $F\ge D$, choose $m_0\sim M$ coprime to $q$ and
$c_q=m_0 n_0\bmod q$. All coefficients $b_{q,f}$ are
nonpositive, since $f>F$ implies $d>D$. The characters
align in \eqref{eq:law}, so $|K_q(m_0,n_0)|\gg k_qU/Q$.

If $D>F$, let $m_0$ be the power of two in $(M,2M]$.
Write $q=2^h q'$ with $q'$ odd and $h\ge1$. Choose a unit
$c_q$ with $c_q/n_0\equiv m_0\bmod q'$. Now $C_q(F)=0$,
and $l=c_q/n_0-m_0$ is odd and divisible by $q'$.
The sum over all additive frequencies is zero, so
\[
    qK_q(m_0,n_0)=\sum_{\substack{d\mid q\\d\le D}}c_d(l)
       =\sum_{\substack{r'\mid q'\\D/2<r'\le D}}\varphi(r')
                   \gg k_q U.
\]
Indeed $c_{2r'}(l)=-c_{r'}(l)$ and higher powers of two
give zero. Each $r$ from \eqref{eq:rep} occurs in the sum.

In both cases $|T_q|^2\gg X k_q^2 U^2/Q^2$.
Use $k_q^2\ge k_q$ and sum. This proves the third lower
bound, and taking the largest of the three proves
\eqref{eq:three}.

%% file: references.tex
\subsect{Acknowledgement}
I thank Runbo Li for suggesting the study of balanced
bilinear sums in a fixed residue class beyond the
square-root level, without restrictions on the factorization
of the modulus. This question motivated the fixed-class
examples in the present work.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature searches and
internal checks. These are proposed proofs. No part is
claimed to have been verified and understood by a human.
The file \texttt{cutoffs\_checks.js} tests finite examples
of the character identities, grid cover, fixed-class
averages, prime factor formulas, polynomial ratios and
the two-center count.
The asymptotic statements rely on the proofs above.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12.4pt}\selectfont

\endgroup